\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[hmargin=1.05in,top=1in,bottom=1in]{geometry}
\usepackage[
 hyperfootnotes=false,colorlinks,linkcolor={blue},citecolor={magenta},
 filecolor={blue},urlcolor={blue},plainpages=false,pdfpagelabels
]{hyperref}
\hypersetup{pdftitle={Fourier denominators and monodromy on modular curves},pdfauthor={Haowu Wang, Shaoyun Yi, and Bohan Zhang}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\HH}{\mathfrak H}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\lcm}{lcm}
\newcommand{\dd}{\mathrm d}
\makeatletter
\@namedef{subjclassname@2020}{
  \textup{2020} Mathematics Subject Classification}
\makeatother
\title[Fourier denominators and monodromy]{Fourier denominators and monodromy on modular curves}
\author{Haowu Wang}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan 430072, Hubei, China}
\email{haowu.wangmath@whu.edu.cn}
\author{Shaoyun Yi}
\address{School of Mathematical Sciences, Xiamen University, Xiamen, Fujian 361005, China}
\email{yishaoyun926@xmu.edu.cn}
\author{Bohan Zhang}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan 430072, Hubei, China}
\email{bhzhang.math@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
We prove that the first Fourier primitive of a weakly holomorphic congruence modular form of weight \(k\ge2\) with coefficients in a number field has bounded denominators at a cusp exactly when its full Eichler class vanishes. Otherwise the common denominators grow at least exponentially, at a uniform effective rate for fixed weight, group, character and cusp parameter.
For a normalized cuspidal newform the lower exponential rate of the integer denominators equals the lower natural density of primes ordinary at some coefficient place, giving an effective positive lower bound in every weight \(k\ge2\), level and nebentypus. The same primitive criterion applies to extensions in the monodromy of logarithmic vector-valued modular forms for \(\mathrm{PSL}_2(\Z)\). Any component whose expansion in \(e^{\pi i\tau}\) is a power series with algebraic coefficients of bounded denominator is weakly holomorphic quasi-modular on a congruence subgroup. This answers Question~7.4.5 of Calegari, Dimitrov and Tang. Its weights are determined by the Jordan block sizes of a power of cusp translation on the continuation space of the normalized component.
\end{abstract}
\maketitle

\section{Introduction}
We ask whether the denominators at one cusp detect the period class of a modular differential.
Calegari, Dimitrov and Tang showed that a scalar modular form on a finite-index subgroup with bounded Fourier denominators is modular on a congruence subgroup \cite[Theorem~1.0.1 and Remark~6.3.1]{CDT25}.
Starting with a congruence form \(g=\sum b_nq^n\) at a cusp of width one, we study the denominators in its first Fourier primitive, given by
\[
 J_g=\sum_{n\ne0}\frac{b_n}{n}q^n,
 \qquad p\,[q^{pm}]J_g=\frac{b_{pm}}{m}\quad(p\nmid m).
\]
In weight \(k\ge2\), \(J_g\) is the nonconstant Fourier part of the last coordinate of a primitive of \(2\pi i\,g(z)(z,1)^{k-2}\,dz\), with \(q=e^{2\pi iz}\).
We prove that a nonzero Eichler class forces exponential growth of its common denominators.

For a normalized newform \(f\), Hecke multiplicativity gives \(a_{pm}=a_pa_m\) for \(p\nmid m\), and \(a_1=1\).
Thus at a good unramified prime \(p\), some coefficient of \(J_f\) at such an index has a denominator at \(\lambda\mid p\) exactly when \(a_p\) is a \(\lambda\)-adic unit.
For \(\sqrt X<p\le X\) these are all the indices through \(X\) divisible by \(p\).
The smaller primes contribute \(o(X)\) to the logarithm of the common denominator, so the denominator theorem gives a positive lower density of ordinary primes in every weight.
For non-CM newforms of weight at least four, even infinitude was listed as open in \cite[\S1.1]{BCG+25}.

For an integral component of a logarithmic vector-valued modular form, division by the Fourier index occurs in the equation of a monodromy extension.
On each nonzero Fourier mode \(n\), the Euler operator acts as \(n+\partial_L\), where \(L\) is the cusp logarithm. Solving the equation divides the leading coefficient in \(L\) by \(n\).
Once the simple constituents have been identified, a nonsplit extension would give a sum of first Fourier primitives integral outside finitely many primes, with a nonzero Eichler class in at least one weight.
The Hasse polynomial separates these weights modulo \(p\), so the period criterion rules out such an extension.
The remaining symmetric powers give the quasi-modularity predicted by Calegari, Dimitrov and Tang \cite[Question~7.4.5]{CDT25}.

\subsection{Fourier primitives and Eichler classes}
Let \(g\in M_k^!(\Gamma,\chi)\) be weakly holomorphic of integral weight \(k\ge2\) on a congruence subgroup, with \(\chi\) trivial on a principal congruence subgroup.
Choose a cusp represented by \(\sigma\in\mathrm{SL}_2(\Z)\) and a positive integral period \(w\) of \(g|_k\sigma\).
Suppose that the Fourier expansion at this cusp has coefficients in a number field \(K\), and write
\begin{equation}\label{eq:primitive}
 Q=e^{2\pi iz/w},\qquad
 (g|_k\sigma)(z)=\sum_{n\ge n_0}b_nQ^n,\qquad
 J_g=\sum_{n\ne0}\frac{wb_n}{n}Q^n .
\end{equation}
The cusp and period in \(J_g\) are fixed, and the constant term is omitted.
For a Laurent series \(J\) over \(K\) with finite principal part, let \(\mathfrak d_X(J)\subseteq\OO_K\) be the ideal of integral multipliers clearing all coefficients of index at most \(X\).
Write \(D_X(J)\) for the positive generator of \(\mathfrak d_X(J)\cap\Z\).
Put \(d=k-2\), \(V_d=\operatorname{Sym}^d\C^2\), \(v(z)=(z,1)^{\mathsf t}\) and \(\theta=(2\pi i)^{-1}d/dz\).
The periods of the differential \(\omega_g=g(z)v(z)^d\,dz\) define the full Eichler class \([\omega_g]\in H^1(\Gamma,\chi\otimes V_d)\).

\begin{theorem}[Eichler--Bol criterion]\label{thm:criterion}
The following conditions are equivalent.
\begin{enumerate}
\item \(\displaystyle\liminf_{X\to\infty} X^{-1}\log D_X(J_g)=0\).
\item One positive integer clears every coefficient of \(J_g\).
\item \([\omega_g]=0\).
\item \(g=\theta^{k-1}H\) for some \(H\in M_{2-k}^!(\Gamma,\chi)\).
\end{enumerate}
For fixed \(k,\Gamma,\chi,\sigma,w\), there is an effective \(c>0\) such that every \(g\) with nonzero class satisfies
\[
 \liminf_{X\to\infty}\frac{\log\mathrm N\mathfrak d_X(J_g)}{[K:\Q]X}\ge c .
\]
For a form on \(\Gamma_0(N)\) with Dirichlet nebentypus, one may take \(c=c_{k,N}\) at infinity with period one, where
\begin{equation}\label{eq:uniformgap}
 c_{k,N}=\frac{C}{k\Psi(N)\log^2(2N)\log^2(2kN)},\qquad
 \Psi(N)=N\prod_{p\mid N}(1+p^{-1}),
\end{equation}
with an effective absolute constant \(C>0\).
\end{theorem}

The equivalence of \textup{(3)} and \textup{(4)} is the classical de Rham description of the Bol quotient \cite[Theorem~5.1]{KS16}.
The denominator bound in the theorem is independent of the pole orders and of \(K\).
Pa\c sol and Zudilin record the expectation that a nonzero holomorphic modular form in \(q\Z[[q]]\) cannot have an integral first primitive \cite[abstract and \S2]{PZ22}.
Every such form of weight at least two on a congruence subgroup has nonzero Eichler class, so its first primitive has positive lower exponential denominator growth.
For weakly holomorphic forms the kernel can be nontrivial.
For trivial character, weight \(k>2\) and zero constant term, the criterion proves the weakly holomorphic case of the magneticity conjecture of B\"onisch, Duhr and Maggio \cite[Conjecture~5.1]{BDM24} (see \S\ref{sec:criterion}).

After deleting the Fourier terms of index divisible by a good prime \(\ell\), the complex Eichler class remains nonzero.
On an ordinary neighborhood at \(\ell\), Coleman's Frobenius and trace calculation gives a primitive of the depleted differential.
We use these two facts to estimate a Taylor determinant in the Legendre periods and the Fourier primitive (\S\S\ref{sec:parameters}--\ref{sec:criterion}).

\subsection{Ordinary primes}
For Ramanujan's discriminant \(\Delta=\sum_{n\ge1}\tau(n)q^n\), the ordinary primes are those with \(p\nmid\tau(p)\).
Gouv\^ea investigated the distribution of nonordinary primes for level-one eigenforms \cite[pp.~195--196 and \S3]{Gou97}.
The only nonordinary primes for \(\Delta\) up to \(10^{10}\) are \(2,3,5,7,2411,7758337633\) \cite{LR10}.
Calegari, Dimitrov and Tang observed that infinitude would follow if no fixed \(A\ge1\) makes \(A^n\lcm(1,\ldots,n)^{10}\tau(n)/n^{11}\) integral for every \(n\) \cite[\S15.5]{CDT24}.

Our companion paper proves that the ordinary primes for \(\Delta\) have lower relative natural density greater than \(1/500\).
The Hecke recurrence identifies the prime powers in the common denominators of \(\tau(n)/n\), and explicit \(2\)-adic and complex estimates for a Fourier coefficient determinant give exponential growth of those denominators \cite[Theorem~1.1, Proposition~1.2 and Lemma~1.4]{WangDelta}.
For general weight and level, algebraic independence from Lemmas~\ref{lem:complex-periods} and~\ref{lem:nonzero-depletion} gives a nonzero Taylor minor. We bound it at infinity by Cauchy's inequality and at every place above a fixed good prime by Lemma~\ref{lem:effequation}.

Let \(f=\sum_{n\ge1}a_nq^n\in S_k(\Gamma_0(N),\chi)\) be a normalized cuspidal newform of integral weight \(k\ge2\), with \(q=e^{2\pi iz}\), and take \(K=\Q(a_n:n\ge1)\).
For \(p\nmid N\operatorname{disc}(K)\) let
\[
 w_f(p)=\frac1{[K:\Q]}\sum_{\substack{\lambda\mid p\\a_p\in\OO_{K_\lambda}^{\times}}}
                [K_\lambda:\Q_p],\qquad S_f=\{p:w_f(p)>0\},
\]
where \(w_f(p)=0\) at the finitely many excluded primes.
We normalize \(v_\lambda(p)=1\) for \(\lambda\mid p\) and put \(v_\lambda(0)=+\infty\).
Thus \(S_f\) consists of the good unramified rational primes at which \(f\) is ordinary at some coefficient place.
Write \(\underline\delta(S)\) for the lower natural density of \(S\) among the primes.

\begin{theorem}\label{thm:ordinary}
For every such newform, with \(J_f=\sum_{n\ge1}(a_n/n)q^n\), one has
\begin{equation}\label{eq:densityidentity}
 \underline\delta(S_f)=\liminf_{X\to\infty}\frac{\log D_X(J_f)}{X}>0 .
\end{equation}
More precisely, with \(c_{k,N}\) as in \eqref{eq:uniformgap},
\begin{equation}\label{eq:uniformdensity}
 \underline\delta(S_f)\ \ge\
 \liminf_{X\to\infty}\frac1{\pi(X)}\sum_{p\le X}w_f(p)
 \ \ge\ c_{k,N} .
\end{equation}
In weight two the lower mean of \(w_f(p)\) is at least \(1/2\).
\end{theorem}

For \(\sqrt X<p\le X\), Hecke multiplicativity shows that \(p\mid D_X(J_f)\) precisely when \(p\in S_f\), apart from the finitely many excluded primes.
The ideal norm counts the ordinary places above \(p\) with their local degrees.
The two asymptotics in \eqref{eq:weightedden} give the passage from Theorem~\ref{thm:criterion} to Theorem~\ref{thm:ordinary}.

At an ordinary place above \(p\nmid N\), let \(\alpha,\beta\) be the roots of \(X^2-a_pX+\chi(p)p^{k-1}\), with \(\alpha\) the unit root.
The identities \(U_pf=a_pf-\alpha\beta f(pz)\) and \(U_p(f(pz))=f(z)\) give \(f(z)-\beta f(pz)\) as an ordinary stabilization with \(U_p\)-eigenvalue \(\alpha\).
For the ordinary projector construction when \(p\ge5\), see \cite[discussion between (1.21) and (1.22)]{Hid86}.
Boxer, Calegari, Gee, Newton and Thorne explain the role of these ordinary places in choosing auxiliary primes for automorphy lifting in higher weight \cite[\S1.1]{BCG+25}.
Our convention for a rational ordinary prime agrees, away from the discriminant of \(K\), with that of Gee \cite[Definition~3.1]{Gee09}.
Ordinarity at every place above \(p\) is the stronger condition \(p\nmid\mathrm N_{K/\Q}(a_p)\).
In weight two it describes ordinary reduction of the associated abelian variety \cite[Theorem~4.1.1]{Suh20}\cite[Theorem~1.6 and Proposition~3.12]{WZ26}.

For a non-CM newform of weight two or three, Gee proved that \(S_f\) has density one \cite[Lemma~3.2]{Gee09}.
Indeed \(p\notin S_f\) at a good unramified prime gives \(a_p/p\in\OO_K\), whose conjugates are bounded by \(2p^{(k-3)/2}\) \cite{Del74}.
In these two weights only finitely many values are possible, and Serre's estimates for the Galois representations control the corresponding trace conditions \cite[Th\'eor\`eme~15, Corollaire~1]{Ser81}.
The bound on the conjugates grows with \(p\) for \(k\ge4\).
For a CM form in any weight the split primes are ordinary at every coefficient place and the inert primes have \(a_p=0\), giving density \(1/2\) \cite[Proposition~4.4 and Theorem~4.5]{Rib77}.

\subsection{Integral components of logarithmic vector-valued modular forms}
Calegari, Dimitrov and Tang asked whether a component of a logarithmic vector-valued modular form with an integral power series in \(e^{\pi i\tau}\) must be weakly holomorphic quasi-modular on a congruence subgroup \cite[Question~7.4.5]{CDT25}.
For semisimple cusp translation, Calegari, Dimitrov and Tang proved that one component with an integral Fourier expansion is modular of the original weight on a congruence subgroup \cite[Remark~7.3.2 and Theorem~7.3.3]{CDT25}.
Franc and Mason studied the denominators of the components of two-dimensional representations \cite[Theorem~1.2]{FM14}.
When translation has a Jordan block of size \(s\), the other branches may contain powers of the cusp logarithm up to degree \(s-1\) \cite[\S2]{KM11}.
For a prescribed symmetric power of the standard representation, the relation to quasi-modular forms is classical \cite[Theorem~2.3]{Zem15}.
Here the representation on the continuations of the component is itself to be determined.

Let \(F:\HH\to\C^m\) be holomorphic of integral weight \(k_0\) for a representation \(\rho\) of \(\mathrm{PSL}_2(\Z)\), pulled back to \(\mathrm{SL}_2(\Z)\).
In particular,
\[
 F(\gamma\tau)=(c\tau+d)^{k_0}\rho(\gamma)F(\tau),
 \qquad \gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}.
\]
We assume at most exponential growth as \(\Im\tau\to\infty\) on each bounded vertical strip.
For a nonzero component \(F_j\) put \(q_2=e^{\pi i\tau}\), \(b=\vartheta_3(\tau)^2\), and let
\[
 g=b^{-k_0}F_j,\qquad W=\langle g\circ\gamma:\gamma\in\Gamma(2)\rangle_{\C}.
\]
Write \(T\) for translation by one and \(\overline{\Z}\) for the algebraic integers in \(\C\).

\begin{theorem}\label{thm:integral}
If \(AF_j\in\overline{\Z}[[q_2]]\) for some positive integer \(A\), then for some positive multiple \(M\) of four,
\[
 F_j\in\widetilde M^!(\Gamma(M))=M^!(\Gamma(M))[E_2].
\]
For \(F_j\ne0\), the translation \(T^M\) is unipotent on \(W\).
Its distinct Jordan block sizes \(d+1\) give exactly the weights \(k_0+d\) occurring in \(F_j\).
The depth in weight \(k_0+d\) is at most \(d\).
\end{theorem}

Here \(M^!\) allows poles at the cusps. For the differential-ring description in the setting of Question~7.4.5, see \cite[Lemma~7.4.4]{CDT25}.
The largest shift in weight is at most \(\dim W-1\), and when \(T^2\) is semisimple on \(W\) the component is modular of weight \(k_0\).
The examples at the end of Section~\ref{sec:extensions} attain the depth bound in every degree.
Sections~\ref{sec:integral}--\ref{sec:extensions} determine the differential equation of \(g\) and its monodromy.
The Hasse polynomial and \(p\)-curvature identify the simple constituents as symmetric powers of the Legendre connection tensored with multiplicity spaces.
A complex change of parameter makes the horizontal sections of these spaces algebraic.
Once Lemma~\ref{lem:mixed} rules out nonsplit extensions, the periodic branch \(g\) is a polynomial in \(b\) and its derivative with respect to \(\lambda/16\), with congruence modular functions as coefficients.
The degrees of its homogeneous parts give the shifts in weight.

\section{Fourier expansions and periods on modular curves}\label{sec:parameters}

We record the denominators of congruence forms at a marked cusp and choose integral Legendre coordinates for the comparison of complex and finite places.
The normalized Hecke expansion is in \(q=e^{2\pi iz}\), whereas the width of the cusp on \(X(2)\) is two.
Set \(t=e^{\pi iz}\), so that \(q=t^2\).
When \(z=\tau\), \(t\) is the nome \(q_2\) of Question 7.4.5.
After the change \(z=2\tau/M\) in \S\ref{sec:algapp} one has \(q_2=t^{M/2}\).
We shall pass between this parameter and the rational coordinate \(u\) on the Legendre line.

\subsection{Fourier expansions at a marked cusp}
\begin{lemma}\label{lem:cusp-integrality}
Let \(g\) be a weakly holomorphic congruence form of integral weight \(k\).
Suppose its Fourier expansion at a marked cusp, taken with respect to a positive integral period, has coefficients in a number field.
Then these coefficients have a common denominator, and the coefficientwise conjugate series are again Fourier expansions of weakly holomorphic congruence forms.
\end{lemma}
\begin{proof}
At the cusp \(\sigma\infty\) of period \(w\), put \(h(z)=(g|_k\sigma)(wz)\) and choose \(L\ge4\) with \(g|_k\sigma\) fixed by \(\Gamma(L)\).
Conjugation by \(\operatorname{diag}(w,1)\) takes \(\Gamma(wL)\) into \(\Gamma(L)\).
Thus \(h\) is fixed by \(\Gamma(wL)\) and translation by one, which generate \(\Gamma_1(wL)\) by reduction modulo \(wL\).
A power of \(\Delta\) clears the cusp poles of \(h\).
The integral Fourier basis on \(\Gamma_1(wL)\) and \(q/\Delta\in\Z[[q]]\) give both assertions \cite[Corollaries 12.3.8--12.3.9]{DI95}.
\end{proof}

For a tuple \(G=(G_1,\ldots,G_s)\) of series, put \(D_X(G)=\operatorname{lcm}_{1\le i\le s}D_X(G_i)\).
When \(G\) is a Taylor series and \(s(x)\in x+x^2\Z[[x]]\), substitution in either direction is integral and lower triangular, so
\[
 D_X(G(s(x)))=D_X(G(x)),\qquad
 D_X(G(x^a))=D_{\lfloor X/a\rfloor}(G(x))\quad(a\in\Z_{\ge1}).
\]
We apply these identities after clearing or removing any fixed principal part.

Put \(B=\vartheta_3(z)^2\). On \(\Gamma(2)\) it has the weight-one transformation law
\[
 B|_1\gamma=\varepsilon(\gamma)B,\qquad
 \varepsilon(\gamma)=(-1)^{(\gamma_{22}-1)/2}.
\]
Indeed \(\gamma_{22}\bmod 4\) is multiplicative on \(\Gamma(2)\).
The theta transformation formulas \cite[\S20.7(viii)]{DLMF} give \(B|_1T^2=B\) and \(B|_1S=-iB\) for \(S=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)\). Thus \(T^2,ST^{-2}S^{-1},-I\) act on \(B\) with signs \(1,1,-1\), as prescribed by \(\varepsilon\). In particular \(\varepsilon\) is trivial on \(\Gamma(4)\).

Jacobi's theta series give
\begin{equation}\label{eq:theta-mark}
 u=\frac{\lambda(z)}{16}=\frac{\vartheta_2(z)^4}{16B^2},
 \qquad uB^2=t\Big(\sum_{n\ge0}t^{n(n+1)}\Big)^4,
 \qquad B^2=\Big(1+2\sum_{n\ge1}t^{n^2}\Big)^4 .
\end{equation}
Thus \(u(t)\in t+t^2\Z[[t]]\) and its inverse \(t(u)\in u+u^2\Z[[u]]\) identify the open unit disks at every finite place.
Jacobi's product for \(\vartheta_3\) shows that \(B\) has no zero for \(|t|<1\).
With the supremum norm at \(|t|=\rho=e^{-1/A}\), \(A>0\), Gaussian comparison gives
\begin{equation}\label{eq:thetabound}
 \max\{\|uB^2\|_\rho,\|B^2\|_\rho\}\le(1+\sqrt{\pi A})^4,
 \qquad \sum_{n\ge1}e^{-n^2/A}\le\int_0^\infty e^{-x^2/A}\,\dd x .
\end{equation}

\subsection{Periods and the differential equation}
The cusps of the Legendre line are \(0,1/16,\infty\).
Put \(D=u(1-16u)\) and write a prime for \(d/du\).
The complete elliptic integral and its complementary integral yield the solutions \(B,zB\) of the Legendre equation.
In our coordinate the identities are
\begin{equation}\label{eq:criterion-leg}
 B={}_2F_1(\tfrac12,\tfrac12;1;16u)=
   \sum_{n\ge0}\binom{2n}{n}^{\!2}u^n,\qquad
 (DB')'=4B,\qquad t\frac{du}{dt}=DB^2 .
\end{equation}
The theta--hypergeometric identification and the complementary period are classical \cite[\S\S19.5, 20.7, 20.9, 23.15]{DLMF}.
The coefficient recurrence gives the differential equation.
Abel's identity makes \(D\det Y\) constant, and \(z=(\pi i)^{-1}(\log u+O(u))\) fixes its value at the cusp.
Thus
\begin{equation}\label{eq:legendre-frame}
 Y=\begin{pmatrix}B&zB\\ B'&(zB)'\end{pmatrix},
 \qquad \det Y=B^2\frac{dz}{du}=\frac1{\pi iD},
\end{equation}
which also gives the last identity in \eqref{eq:criterion-leg}.
The first column, expanded at \(u=0\) with \(B(0)=1\), specifies the period used at the finite places as well.

\subsection{The Hasse polynomial}
At a fixed prime the zeros of the Hasse polynomial locate the supersingular disks in \S\ref{sec:effective}.
Its logarithmic derivative determines the period direction in \S\ref{sec:algapp}, and a simple zero separates the weights in \S\ref{sec:extensions}.
For an odd prime \(p\) put \(m=(p-1)/2\) and write a bar for reduction modulo \(p\).
In \(\mathbb F_p[u]\) set
\begin{equation}\label{eq:hasse-period}
 A_p(u)=\sum_{i=0}^{m}\binom{2i}{i}^{\!2}u^i
       =\sum_{i=0}^{m}\binom mi^{\!2}(16u)^i .
\end{equation}
The second equality follows from \(\binom mi=(-1)^i4^{-i}\binom{2i}{i}\) in \(\mathbb F_p\).
Up to the sign \((-1)^m\), this is the coefficient of \(X^{p-1}\) in
\(\bigl(X(X-1)(X-16u)\bigr)^m\), hence the Hasse polynomial of the Legendre family.
Its \(m\) roots are the distinct supersingular parameters, away from \(0,1/16,\infty\) \cite[proof of Theorem 2.9.4]{KM85}.
On the marked Fourier branch Lucas's congruence applied to \eqref{eq:criterion-leg} gives
\begin{equation}\label{eq:hasse-derivative}
       \overline B=A_p\,\overline B^{\,p},\qquad
       \overline{B'/B}=A_p'/A_p .
\end{equation}
The second identity follows by differentiation.
\section{An arithmetic comparison of Taylor determinants}\label{sec:determinant}

We estimate the denominators of Taylor coefficients by comparing a nonzero minor at the finite and infinite places.

Fix a rational prime \(\ell\) and normalize \(|\ell|_\ell=\ell^{-1}\) on the completed algebraic closure \(\C_\ell\) of \(\Q_\ell\).
Let \(\mathcal G_\ell\) be the field of meromorphic germs on analytic neighborhoods of the unit Gauss point of the Berkovich \(u\)-line over \(\C_\ell\).
Restriction to annuli \(r<|u|_\ell<1\), \(r<1\), embeds it in the fraction field of the Robba ring in the direction of zero.
Relations between Taylor series over \(\mathcal G_\ell\) are taken in that fraction field.

\begin{theorem}\label{thm:det}
Fix embeddings of a number field \(K\) into \(\C\) and \(\C_\ell\), the latter inducing the place \(v_0\).
Let \(F=(F_1,\ldots,F_s)\in K[[u]]^s\) be algebraically independent over \(\C(u)\).
Suppose that its entries are coordinates of a solution of a finite-rank linear differential system over \(\C(u)\).
At \(u=0\) suppose that, after finite ramification, a fundamental matrix and its inverse have convergent expansions in Laurent series with finite principal parts and polynomial logarithms.
Assume that every complex conjugate of \(F_i(u(t))\) is holomorphic for \(|t|<1\), and that \(F_i(u)\) converges for \(|u|_{v_0}<1\).
If the \(F_i\) are algebraically dependent over \(\mathcal G_\ell\), then
\[
 \liminf_{X\to\infty}\frac{\log D_X(F)}X>0.
\]
\end{theorem}

\subsection{Orders of vanishing}
Let \(G_1,\ldots,G_c\) be Taylor series over a number field, linearly independent over \(\C(u)\).
For \(H\ge1\) form the coefficient matrix with columns
\[
 u^jG_i,\qquad 0\le j\le H,\quad 1\le i\le c,\qquad T=(H+1)c .
\]
Read the rows from index zero, retaining each row which increases the rank.
Write \(v_1<\cdots<v_T\) for their indices and \(\Delta_H\) for their determinant in a fixed column order.
An invertible lower triangular change of rows preserves the indices and multiplies \(\Delta_H\) by the product of the diagonal entries at the selected rows, since every skipped row lies in the span of earlier rows.
In particular, substitution by \(U(t)\) with \(U(0)=0\), \(U'(0)\ne0\), multiplies the minor by \(U'(0)^{\sum_i v_i}\).
Multiplying all columns by a series with constant term one preserves the minor.

Arithmetic holonomy bounds relate the derivative of a uniformizing parameter to the denominators of a solution \cite[Theorem 2.0.1]{CDT25}.
The dependence on the symmetric degree in the next estimate matters when we reduce the same determinant at varying primes in \S\ref{sec:algapp}.
For the general method of functional multiplicity estimates for differential systems, see \cite[\S3.1]{Fis18}.

\begin{lemma}\label{lem:pivot}
Let \(G_1,\ldots,G_c\) be monomials of total degree at most \(n\) in the coordinates of one solution of a rank-\(a\) system over \(\C(u)\), and assume that they are linearly independent over \(\C(u)\).
Suppose that a fundamental matrix of the system and its inverse have the local expansions in Theorem~\ref{thm:det}.
With \(N_n=\binom{n+a}{a}\) one has
\[
 v_T\le N_nH+O(N_n^2+nN_n),
\]
where the implied constant depends only on the initial system and its basis.
For a fixed rank-\(a\) system and a set of its coordinates alone, the bound is \(v_T\le aH+O(1)\).
\end{lemma}
\begin{proof}
Use the direct sum of the symmetric powers of degrees \(0,\ldots,n\) of the given system.
Its matrix \(A_n\) has a common polynomial denominator \(Q\) and \(\deg(QA_n)\) is bounded independently of \(n\), since a derivative replaces just one factor.
A fundamental matrix \(Y\) and its inverse have entries of order at least \(-L(n+1)\) for a fixed \(L\).
The order of a Puiseux--logarithmic expansion is the smallest exponent with nonzero polynomial coefficient in the logarithm.
Differentiation lowers it by at most one.

A nonzero linear combination \(y\) of the columns has the form \(P_0 x\) for a polynomial row \(P_0\) of degree \(\le H\) and a solution column \(x\).
By a constant change of basis we may take \(x\) as the first column of \(Y\).
Define \(P_{i+1}=P_i'+P_iA_n\).
Then \(Q^iP_i\) is polynomial of degree \(\le H+O(i)\), since applying \(P\mapsto P'+PA_n\) costs one power of \(Q\) and adds bounded degree to the numerator.
Let \(P\) consist of the first \(\mu\) rows \(P_0,\ldots,P_{\mu-1}\) up to the first dependence.
The dependence of \(P_\mu\) gives \((PY)'=C(PY)\) for a rational \(\mu\times\mu\) matrix \(C\).
By Abel's identity every nonzero maximal minor of \(PY\) has logarithmic derivative \(\operatorname{tr} C\), so all such minors have the same order.
Some maximal minor of \(P\) has order at most \(\mu H+O(\mu^2)\), by the degree of its numerator.
Cauchy--Binet in \(P=(PY)Y^{-1}\) therefore bounds the common order by \(\mu H+O(\mu^2+n\mu)\).
The nonzero first column \((y,y',\ldots,y^{(\mu-1)})^{\mathsf t}\) of \(PY\) extends to a nonzero maximal minor.
Each remaining entry is a derivative of order at most \(\mu-1\) of an entry of \(P_0Y\), and therefore has order of vanishing at least \(-L(n+1)-(\mu-1)\).
Expansion along the first column bounds the order of this minor below by \(\ord_0 y-O(\mu^2+n\mu)\).
Take a combination zero on the first \(T-1\) selected rows and nonzero on the last.
It has order \(v_T\) and \(\mu\le N_n\), as required.
For coordinates alone use the initial system itself in the same Wronskian argument, so that \(\mu\le a\).
\end{proof}

\subsection{A height inequality}
Let \(K\) be a number field.
Use absolute values extending the usual absolute value at infinity and \(|p|_p=p^{-1}\), weighted by \(n_v=[K_v:\Q_p]/[K:\Q]\), with \(\Q_\infty=\mathbf R\).
For a nonempty set \(S\) of places above \(\ell\), put \(\alpha_S=\sum_{v\in S}n_v\) and
\[
 h^{(S)}(x)=\sum_{v\nmid\infty,\ v\notin S} n_v\log^+|x|_v
 \qquad (x\in K^\times).
\]
Let \(R>1\) belong to \(|\C_\ell^\times|_\ell\).
At each \(v\in S\) choose a domain
\begin{equation}\label{eq:rationaldomain}
 \Omega_v=\{|u|_v\le R,\quad |u-a_i|_v\ge R^{-1},\quad 1\le i<a_v\},
\end{equation}
with integral centers of distinct reductions, using zero for a center reducing to zero.
Such a domain contains an annulus \(r<|u|_v<1\) in the direction of the marked cusp.
Put \(a=\max_{v\in S}a_v\).

\begin{proposition}\label{prop:minor-height}
Suppose \(v_T\le AH+O(1)\) and all conjugates of the \(G_i(u(t))\) are holomorphic for \(|t|<1\).
At each \(v\in S\), suppose the \(G_i\) lie on the marked annulus in the \(\mathcal O(\Omega_v)\)-span of \(h\) Taylor series converging for \(|u|_v<1\).
Then
\begin{equation}\label{eq:minor-height}
 \liminf_{H\to\infty}\frac{h^{(S)}(\Delta_H)}{TH}
 \ge \frac{\alpha_S}{2}\left(\frac{c}{ah}-1\right)\log R
             -1-4\log(1+\sqrt{\pi A}).
\end{equation}
\end{proposition}

\begin{proof}
At each complex embedding substitute \(u=u(t)\) and multiply all columns by \(B^{2H}\).
The resulting columns \((uB^2)^j(B^2)^{H-j}G_i(u(t))\) have the same selected minor.
Cauchy's bound on \(|t|=e^{-1/A}\) and \eqref{eq:thetabound} give
\[
 \log|\Delta_H|_v\le 4TH\log(1+\sqrt{\pi A})+Tv_T/A+O(T)+\log(T!).
\]

At \(v\in S\) take \(|\lambda|_v=R\).
The affinoid algebra of \(\Omega_v\) is a Tate algebra quotient in the generators \(u/\lambda\) and \(1/(\lambda(u-a_i))\).
Write \(Y_1,\ldots,Y_h\) for the given Taylor series.
Expanding the coefficients in these generators expresses each \(u^jG_i\) on the marked annulus as a sum of terms \(WY_b\) with coefficients \(O(R^{j-l})\), where
\[
             W=u^{\alpha}\prod_i(u-a_i)^{-\beta_i},
             \qquad l=\alpha+\sum_i\beta_i.
\]
Indeed \(u^j=\lambda^j(u/\lambda)^j\) and the coefficients of each restricted series are bounded.
The monomials of degree \(l\le L\) have pole order at most \(L\) at each center and at infinity, so their span on \(\mathbb P^1\) has dimension at most \(1+aL\).
This follows also by clearing \(\prod_i(u-a_i)^L\).
Consequently in a nonzero determinant of columns \(WY_b\) with ordered degrees \(l_1\le\cdots\le l_T\), one has
\[
                 j\le h(1+a l_j),\qquad
                 \sum_j l_j\ge T^2/(2ah)-O(T).
\]

On a circle \(|u|_v=r<1\) in the marked annulus, with \(Rr>1\), one has \(\|W\|_r\le r^{-l}\).
Thus \(|[u^{v_i}]WY_b|_v\le \|Y_b\|_r r^{-v_i-l}\).
By multilinearity, convergence on this circle and the ultrametric inequality,
\begin{equation}\label{eq:localminor}
 \log|\Delta_H|_v\le\frac{TH}{2}\log R-\frac{T^2}{2ah}\log(Rr)
                     +Tv_T\log(1/r)+O_r(T),
\end{equation}
since the column powers \(j\) sum to \(TH/2\).
The product formula bounds \(h^{(S)}(\Delta_H)\) below by the negative of the sum of the weighted logarithms at \(S\) and at infinity.
Divide by \(TH\), let \(H\to\infty\) and then \(r\uparrow1\), using \(T/H\to c\) and \(v_T/H\le A+o(1)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det}]
Take \(G_i=F^I\) for \(|I|\le n\), so that \(c=\binom{n+s}{s}\).
A polynomial relation over \(\mathcal G_\ell\), made monic in its leading term for a graded monomial ordering, expresses a monomial \(X^\nu\) of degree \(b\ge1\) in terms of smaller ones.
Its finitely many coefficients are analytic on one domain \eqref{eq:rationaldomain} inside their common neighborhood of the Gauss point.
Strict polynomial norm inequalities give a neighborhood basis there.
Factoring the defining polynomials removes smaller disks in finitely many residue directions, and decreasing the outer radius gives the required domain.
Nonzero denominators are invertible on such a domain after shrinking.
Division by the fixed relation expresses the \(G_i\) in the span, over \(\mathcal O(\Omega_\ell)\), of the monomials indivisible by \(X^\nu\).
These converge on the unit disk and number
\[
 h=c-\binom{n-b+s}{s},\qquad \frac c h=\frac{n}{sb}+O(1)
       \quad(n\ge b).
\]
The domain and hence \(a,R\) are independent of \(n\).

Use Lemma~\ref{lem:pivot} to write \(v_T\le N_n H+C_n\).
For each sufficiently large \(X\) choose \(H=\lfloor(X-C_n)/N_n\rfloor\).
Each matrix entry is a coefficient of a product of at most \(n\) of the \(F_i\), multiplied by a power of \(u\). Since \(v_T\le X\), multiplication by \(D_X(F)^n\) clears every entry of the selected \(T\times T\) matrix.
Thus
\[
 D_X(F)^{nT}\Delta_H\in\OO_K,\qquad
 h^{(\{v_0\})}(\Delta_H)\le nT\log D_X(F).
\]
Also \(X/H\to N_n\) as \(X\to\infty\).
Taking \(S=\{v_0\}\) and \(A=N_n\) in \eqref{eq:minor-height} gives
\[
 nN_n\liminf_{X\to\infty}\frac{\log D_X(F)}{X}
 \ge \frac{n_{v_0}}2\left(\frac{c}{ah}-1\right)\log R-1-4\log(1+\sqrt{\pi N_n}).
\]
The first term on the right grows linearly in \(n\), and \(\log N_n=O(\log(2+n))\).
Fixing one sufficiently large \(n\) proves strict positivity.
\end{proof}

\subsection{A complex change of parameter}
At infinity the change of parameter weights a Taylor row by its index.
The sublinear-growth case below is a one-variable instance of Andr\'e's simultaneous uniformization criterion, with the identity parameter at each finite place \cite[Th\'eor\`eme 5.4.3]{And04}.
The determinant proof also gives the lower-limit version for differential systems by the vanishing-order bound in Lemma~\ref{lem:pivot}.
See also \cite[\S1.1]{CDT25} and the formal-curve criterion of Bost and Chambert-Loir \cite[Theorem 6.1]{BCL09}.

\begin{corollary}\label{cor:complex-test}
Let \(h\in K[[u]]\) satisfy \(\log D_X(h)=o(X)\).
For each embedding \(\nu:K\hookrightarrow\C\), suppose \(U_\nu\) is holomorphic near the closed unit disk, with \(U_\nu(0)=0\), and the germ \(h^\nu\circ U_\nu\) extends holomorphically there.
If \(\prod_\nu|U'_\nu(0)|>1\), then \(h\) is algebraic over \(K(u)\).
When \(h\) is a coordinate of a differential system over \(\C(u)\) with the local expansions at zero of Theorem~\ref{thm:det}, the same conclusion holds if \(\liminf_{X\to\infty}X^{-1}\log D_X(h)=0\).
\end{corollary}
\begin{proof}
If \(h\) is transcendental, the \(T=(H+1)(n+1)\) columns \(u^ih^j\), \(0\le i\le H\), \(0\le j\le n\), are independent over \(K\).
For their selected minor \(\Delta_H\), let \(s=\sum_{i=1}^T v_i\ge T(T-1)/2\).
Multiplication of row \(v_i\) by \(D_{v_i}(h)^n\) makes every entry integral.
At embedding \(\nu\), substitution by \(U_\nu\) in the original columns multiplies their minor by \(U'_\nu(0)^s\).
Write brackets for the mean over the embeddings.
Cauchy's inequality on the unit circle and the norm of the row-cleared determinant give
\[
 s\langle\log|U'_\nu(0)|\rangle
 \le n\sum_{i=1}^T\log D_{v_i}(h)
       +\tfrac{TH}{2}\langle\log^+\|U_\nu\|\rangle+O_n(T)+\log(T!).
\]
Indeed the exponent of \(U_\nu\) summed over the columns is \(TH/2\), and \(h^\nu\circ U_\nu\) is bounded on the circle.
For every \(\epsilon>0\) one has \(\log D_m(h)\le \epsilon m+O_\epsilon(1)\), so the first sum is \(o(s)\) for fixed \(n\) as \(H\to\infty\).
Dividing by \(s\) and passing to the limit gives \((n+1)\langle\log|U'_\nu(0)|\rangle\le\langle\log^+\|U_\nu\|\rangle\) for every \(n\), a contradiction.
In the differential case take a sequence \(X\to\infty\) along which \(\log D_X(h)=o(X)\).
For fixed \(n\), Lemma~\ref{lem:pivot} permits \(H=\lfloor(X-C_n)/N_n\rfloor\) with \(v_T\le X\).
The row cost is then at most \(nT\log D_X(h)=o(s)\), giving the same contradiction.
\end{proof}
\section{Fourier primitives and Eichler cohomology}\label{sec:criterion}

We prove Theorem~\ref{thm:criterion} by deleting the Fourier indices divisible by a good prime and comparing the resulting complex periods with a primitive on an ordinary neighborhood.
For a primitive \(I\) of \(\omega_g\) on \(\HH\), its class is represented by
\[
 \gamma\longmapsto I(\gamma z)-\chi(\gamma)\operatorname{Sym}^d(\gamma)I(z).
\]

\begin{lemma}\label{lem:bol-kernel}
Conditions \textup{(3)} and \textup{(4)} of Theorem~\ref{thm:criterion} are equivalent.
Every nonzero holomorphic form of weight \(k\ge2\) has nonzero class.
\end{lemma}
\begin{proof}
On a fine normal principal subgroup \(\Gamma'\subseteq\ker\chi\), the de Rham description of Kazalicki and Scholl \cite[Theorem~5.1]{KS16} and complex comparison identify
\[
 M_{d+2}^!(\Gamma')/\theta^{d+1}M_{-d}^!(\Gamma')
 \simeq H^1(\Gamma',V_d),\qquad g\longmapsto[\omega_g].
\]
Restriction is injective by corestriction.
A Bol preimage on \(\Gamma'\) descends by averaging its weight-\(-d\) translates against \(\chi^{-1}\), since \(\theta^{d+1}\) intertwines the two slash actions.
If \(g\) is holomorphic at every cusp, any Bol preimage is also holomorphic there, since at a cusp of period \(w_c\) the operator multiplies each coefficient of negative index \(n\) by \((n/w_c)^{d+1}\).
The preimage then vanishes for \(d>0\) and is constant for \(d=0\).
\end{proof}

\subsection{Complex periods and depletion}
Write \(F=\C(X(\Gamma'))\) for a congruence group \(\Gamma'\subseteq\Gamma(4)\).
\begin{lemma}\label{lem:complex-periods}
Let \(g\) be weakly holomorphic of weight \(d+2\ge2\) on \(\Gamma'\), with nonzero Eichler class.
Then \(B,B'\) and a scalar primitive \(\int^z g(\zeta)\,d\zeta\) are algebraically independent over \(F\).
\end{lemma}
\begin{proof}
The affine monodromy of the vector primitive of \(\omega_g\) takes values in \(V_d\rtimes\mathrm{SL}_2\).
Its Zariski closure projects onto \(\mathrm{SL}_2\), since \(\Gamma'\) contains powers of opposite elementary unipotents.
The translation kernel is an invariant subspace of the irreducible module \(V_d\).
If it were zero, the affine action would factor through an algebraic action of \(\mathrm{SL}_2\), with a fixed point by complete reducibility on \(V_d\oplus\C\).
This would make \([\omega_g]\) a coboundary, so the kernel contains every translation in \(V_d\).

Since \(B|_1\gamma=B\) on \(\Gamma'\subseteq\Gamma(4)\), the column \(Bv(z)\) and its \(u\)-derivative transform by \(\gamma\).
The matrix with these columns is invertible at a regular point by \eqref{eq:legendre-frame}.
Its last row \((B,B')\) varies over a Zariski dense subset of \(\C^2\) under the projected monodromy.
With this matrix fixed, translations vary the last coordinate \(\int^z g(\zeta)\,d\zeta\) of the vector primitive freely.
After clearing denominators, any polynomial relation holds on this orbit at every regular point, so all its coefficients vanish.
\end{proof}

The full Eichler--Shimura isomorphism
\[
 M_{d+2}(\Gamma)\oplus\overline{S_{d+2}(\Gamma)}
             \ \xrightarrow{\ \sim\ }\ H^1(\Gamma,V_d)
\]
integrates \(F(z)v(z)^d\,dz\) on the holomorphic summand and its complex conjugate on the antiholomorphic summand \cite[(12.2.5) and Theorem 12.2.2]{DI95}.
On a common level, translation and dilation of these integrands give
\begin{equation}\label{eq:pullback-periods}
 A=\begin{pmatrix}a&b\\0&1\end{pmatrix},\qquad
 \Sym^d(A^{-1})A^*\bigl(F(z)v(z)^d\,dz\bigr)=a F(az+b)v(z)^d\,dz
\end{equation}
for \(a\in\Q_{>0}\) and \(b\in\Q\).
Complex conjugation gives the pullback on the second summand.

\begin{lemma}\label{lem:nonzero-depletion}
Let \(f=\sum a_nq^n\) be weakly holomorphic of weight \(k\ge2\) on \(\Gamma_1(N)\).
For \(\ell\nmid N\) put
\[
 f^{[\ell]}(z)= f(z)-\frac1\ell\sum_{j=0}^{\ell-1}f(z+j/\ell)
              =\sum_{\ell\nmid n}a_n q^n.
\]
If \([\omega_f]\ne0\), then \([\omega_{f^{[\ell]}}]\ne0\) on a common principal level.
\end{lemma}
\begin{proof}
By Eichler--Shimura, some component of \([\omega_f]\) is represented by a nonzero holomorphic form \(F\) on \(\Gamma_1(N)\) or its complex conjugate.
By \eqref{eq:pullback-periods}, vanishing after depletion would give \(F=\ell^{-1}\sum_{j=0}^{\ell-1}F(z+j/\ell)\), so \(F\) would have period \(1/\ell\).

The weight-\(k\) stabilizer \(H\) of \(F\) in \(\mathrm{SL}_2(\mathbf R)\) is discrete.
Indeed its Lie algebra is invariant under \(\operatorname{Ad}\Gamma(N)\) and hence, by Zariski density, is an ideal in \(\mathfrak{sl}_2(\mathbf R)\).
The algebra \(\mathfrak{sl}_2(\mathbf R)\) is simple, and \(H\) is closed, so a nonzero Lie algebra would give \(H=\mathrm{SL}_2(\mathbf R)\).
This is impossible, since the rotations fixing a point where \(F\ne0\) act on its weight-\(k\) fiber by a nontrivial character.
The lattice \(\Gamma(N)\) therefore has finite index in \(H\), by hyperbolic area.
If \(F\) had period \(1/\ell\), then
\[
 h=\begin{pmatrix}1&1/\ell\\0&1\end{pmatrix}
   \begin{pmatrix}1&0\\N&1\end{pmatrix}\in H,\qquad
 \operatorname{tr}(h)=2+N/\ell\notin\Z .
\]
Some positive power of \(h\) belongs to \(\Gamma(N)\), so the eigenvalues of \(h\) are algebraic integers.
Their sum is rational and must therefore be integral, a contradiction.
\end{proof}
\subsection{Two modular curves over the ordinary locus}\label{sec:effective}
Let \((G,\chi)\) be either \(\Gamma_0(N)\) with a Dirichlet character, or \(\langle-I,\Gamma_1(N)\rangle\) with the character trivial on \(\Gamma_1(N)\) and of parity \((-1)^k\) at \(-I\).

Let \(f=\sum_{n\ge n_0}a_nq^n\in M_k^!(G,\chi)\) have nonzero Eichler class and Fourier coefficients in a number field \(K\).
By Lemma~\ref{lem:cusp-integrality}, a fixed integer makes its coefficients integral.
This changes the normalized logarithmic norm of a denominator ideal by a bounded amount.
For the proof of the next proposition put \(L_X=[K:\Q]^{-1}\log\mathrm N\mathfrak d_X(J_f)\).
\begin{proposition}\label{prop:uniformweak}
For every such form of nonzero Eichler class, with \(m=[\Gamma(2):\Gamma(2)\cap G]\) and an effective absolute constant \(C>0\),
\[
  \liminf_{X\to\infty}\frac{L_X}{X}\ge
       \frac{C}{k\,m\log^2(2N)\log^2(2kN)} .
\]
\end{proposition}

Fix \(d=k-2\ge0\) and a prime \(\ell\ge5\) with \(\ell\nmid N\).
We use the coordinates of \S\ref{sec:parameters}.
Put
\[
 \Gamma =\Gamma(2)\cap G,\qquad
 \Gamma_\ell=\Gamma\cap\Gamma_0(\ell^2),\qquad
 m=[\Gamma(2):\Gamma],\qquad b=[\Gamma(2):\Gamma_\ell].
\]
For \(G=\Gamma_0(N)\), the action on \(\mathbb P^1(\Z/N)\) gives \(m\le\Psi(N)\).
For either group \(m\le N^2\), by the action on primitive vectors in \((\Z/N)^2\).
Reduction of $\Gamma(2N)\subset\Gamma$ surjects onto $\mathrm{SL}_2(\Z/\ell^2)$, since its elementary unipotents realize every parameter modulo $\ell^2$.
The stabilizer of the standard line is $\Gamma_\ell$, so $b=m\ell(\ell+1)$.
Let $f^c(z)=\overline{f(-\bar z)}$.
Fix a number field \(F\) containing \(K\), its complex-conjugate field, and the fields of definition needed for the character, the tame markings, the two modular curves and their coordinate-ring bases.
The functions used at the two places are
\begin{equation}\label{eq:effZ}
 A_f=u^M f^c/B^k,
 \qquad g=f^{[\ell]}=\sum_{\ell\nmid n}a_nq^n,\qquad
 Z=A_fJ_g,\qquad J_g=\sum_{\ell\nmid n}(a_n/n)q^n.
\end{equation}
Choose \(M\ge0\) so that \(A_f\) and \(Z\) are regular at the marked cusp.
After scaling \(f\) by an integer we may also assume that the fixed principal parts of its primitive are integral.
The multiplier $A_f$ has character $(\chi\varepsilon^d)^{-1}$ on $\Gamma$ and integral algebraic $t$-coefficients, since $B\in1+t\Z[[t]]$.
The theta product gives $B\ne0$ on the upper half-plane, so $A_f$ is holomorphic there.

Let $u_1,\dots,u_{(\ell-1)/2}$ be unramified integral lifts of the distinct supersingular values on the Legendre line over $\overline{\F}_\ell$.
They are units with reductions different from $1/16$.
Their reductions are the simple roots of \(A_\ell(u)\) in \eqref{eq:hasse-period}.
For rational $0<s<1/(\ell+1)$ put
\[
 \Omega_s=\{ |u|_\ell\le\ell^s,\quad |u-c|_\ell\ge\ell^{-s}
                \quad(c=0,1/16,u_1,\dots,u_{(\ell-1)/2})\}.
\]
Write $\Omega_\Gamma$ for the inverse image of $\Omega_s$ in $X(\Gamma)$.
The complementary disks are centered at these points and at infinity, giving \(a=(\ell+5)/2\).

\begin{lemma}\label{lem:effequation}
For each embedding \(F\hookrightarrow\C_\ell\) there are \(h_i\in\mathcal O(\Omega_\Gamma)\) such that on the marked collar
\begin{equation}\label{eq:ordinary-primitive}
             Z=\sum_{i=0}^{d}h_iB^{d-i}(B')^i .
\end{equation}
The map \(X(\Gamma_\ell)\to X(\Gamma)\) forgetting the cyclic subgroup of order \(\ell^2\) has an analytic section over \(\Omega_\Gamma\) that selects the marked Tate branch.
\end{lemma}

\begin{proof}
Work first on $X_1(L)$, $L=8N$, over a finite extension containing the tame markings and coefficients.
Let $\mathcal H$ be the relative de Rham bundle with its logarithmic extension at the cusps, and let $\kappa_d:\omega^{d+2}\to\operatorname{Sym}^d\mathcal H\otimes\Omega^1(\log\mathrm{cusps})$ be the Kodaira--Spencer inclusion.
On Coleman's wide opens
\[
 W_1=\{|E_{\ell-1}|_\ell>\ell^{-\ell/(\ell+1)}\},\qquad
 W_2=\{|E_{\ell-1}|_\ell>\ell^{-1/(\ell+1)}\},
\]
let \(\mathcal F\) be pullback from \(W_1\) to \(W_2\) by the canonical isogeny, and let \(\mathcal V\) be pullback by the dual isogeny followed by trace along \(\varphi:W_2\to W_1\).
They act on the logarithmic de Rham complex of \(\Sym^d\mathcal H\) and commute with \(\nabla\) \cite[(2.2)--(2.4)]{Col96}.
The two isogenies compose to multiplication by \(\ell\), and \(\deg\varphi=\ell\), so \(\mathcal V\mathcal F=\ell^{d+1}\).
Consequently
\[
 P=\ell^{-d-1}\mathcal F\mathcal V,\qquad P^2=P
\]
on the complex over \(W_2\).
On its first cohomology \(P=1\) by Coleman's comparison of the two wide opens and his identity \(\operatorname{Frob}\operatorname{Ver}=\ell^{d+1}\) \cite[(5.1) and Theorem 5.1]{Col96}.
For cusp forms, Darmon and Rotger use the resulting exactness of depletion and give the Tate expansion of the primitive in \cite[proof of Proposition~2.9, (2.38)]{DR14}.

These conclusions also hold with finite cusp poles.
Indeed the quotient by the logarithmic complex is filtered by negative Laurent indices, and on each graded piece the differential is \(nI+N_c\) with \(n<0\) and nilpotent residue \(N_c\).
The graded pieces are exact, and finite pullback and trace preserve meromorphic sections.
Since the wide opens are quasi-Stein \cite[\S1]{Col96}, the comparison holds on global sections.
Thus \((1-P)\kappa_d(f)\) is exact, and applying \(1-P\) to a primitive gives
\[
     \nabla S=(1-P)\kappa_d(f),\qquad PS=0,\qquad
     S\in\Gamma(W_2,\Sym^d\mathcal H(*\mathrm{cusps})).
\]
On passing to the connected full-level curve, we may project \(S\) to the \(\chi\)-eigenspace for \(\Gamma/\Gamma(L)\).
Indeed, for two canonical quotients \(\phi:E\to E/C\) and \(\phi':E'\to E/C\), a marking \(\eta\) is transported to \((\phi'|_{E'[L]})^{-1}(\phi|_{E[L]})\eta\).
This preserves the Weil pairing and commutes with every change of marking, so the character projection commutes with \(P\) as well as \(\nabla\).
The central element acts on \(\Sym^d\mathcal H\) by \((-1)^d=\chi(-1)\).

In the Tate basis \(e,n\) one has \(\nabla e=n\,dq/q\), \(\nabla n=0\) and \(\kappa_d(f)=f e^d\,dq/q\) \cite[(2.13) and \S2.3]{DR14}.
The quotient \(E_q\to E_{q^\ell}\) pulls the target basis back to \(\ell e,n\), and the dual isogeny acts by \(1,\ell\), respectively.
At the full-level cusp take \(q_L=e^{2\pi iz/L}\), so \(q=q_L^L\). The canonical quotient \(x\mapsto x^\ell\) sends the Tate marking given by the classes of \((\zeta_L,q_L)\) to the classes of \((\zeta_L^\ell,q_L^\ell)\) on \(E_{q^\ell}\), where \(\zeta_L\) is a primitive \(L\)-th root of unity.
The trace therefore runs over the \(\ell\) choices \(\zeta_\ell^j q_L\) of the full-level parameter, with \(\zeta_\ell\) a primitive \(\ell\)-th root of unity.
After dividing by \(\ell^{d+1}\), the composite with trace acts on every scalar component in the Tate basis by
\[
     b(q_L)\longmapsto\frac1\ell\sum_{j=0}^{\ell-1}b(\zeta_\ell^j q_L).
\]
This formula also holds for one-forms written with \(dq/q\), since the factors on \(dq/q\) from the two base maps cancel.
On a series in \(q\) it gives the average over \(q\mapsto\zeta_\ell^j q\), since \((L,\ell)=1\).
Thus \((1-P)\kappa_d(f)=g e^d\,dq/q\) on the marked branch.
Let \(\alpha\) be the horizontal covector taking \(e\) to \(1\) and \(n\) to \(0\).
Since \(\theta\alpha^d(S)=g\) and \(\theta(q_L^n)=(n/L)q_L^n\), the nonconstant coefficients of \(\alpha^d(S)\) agree with those of \(J_g\) in \(q_L\).
The condition \(PS=0\) kills the constant term, so \(\alpha^d(S)=J_g\).

The inverse image of \(\Omega_s\) lies in \(W_2\).
Indeed prime-to-\(\ell\) full markings of the Legendre family form a finite \'etale cover \cite[Theorem 3.7.1]{KM85}, with \([-1]\) acting freely on the markings.
In an integral Hodge trivialization above a supersingular disk, the simple Hasse zero gives \(E_{\ell-1}=(u-u_i)\times(\text{integral unit})\pmod\ell\) over an unramified extension.
Thus on its intersection with \(\Omega_s\) we have \(|E_{\ell-1}|_\ell=|u-u_i|_\ell\ge\ell^{-s}>\ell^{-1/(\ell+1)}\).
On every ordinary disk, including those above the three cusps, the Hasse invariant is a unit.
The cusps themselves are excluded from \(\Omega_s\).

Let $e_B$ be the Hodge section represented by $B$ on the full marking and let $e_B'=\nabla_{\partial_u}e_B$.
These sections frame $\mathcal H$ away from the cusps because $B$ has no zero there, $u$ is \'etale there and the Kodaira--Spencer isomorphism identifies $\langle e_B,\nabla e_B\rangle$ with the differential corresponding to $e_B^2$.
Both have character $\varepsilon$ for $\Gamma$.
Hence $A_f S$ has an expansion $\sum_{i=0}^d h_i e_B^{d-i}(e_B')^i$ whose coefficients descend to analytic functions on the inverse image of $\Omega_s$ in $X(\Gamma)$.

Since $\alpha(e_B)=B$ and $\alpha(e_B')=B'$, contracting with $\alpha^d$ gives \eqref{eq:ordinary-primitive}.

For \(E\) on \(W_2\), the canonical quotient \(E'=E/C(E)\) lies on \(W_1\), and both canonical isogenies \(E\to E'\to E'/C(E')\) vary analytically \cite[\S2, (2.1)]{Col96}.
Their composite has cyclic kernel of order \(\ell^2\) when \(v_\ell(E_{\ell-1})<1/(\ell+1)\) \cite[Theorem~3.3 and Definition~3.4]{Buz03}.
Adjoining this subgroup to the tame marking gives the section over \(\Omega_\Gamma\), since the subgroup depends only on \(E\).
On the Tate curve its kernel is \(\mu_{\ell^2}\), the subgroup at the marked cusp of \(X(\Gamma_\ell)\).
\end{proof}

\subsection{The determinant on the two levels}
For \(\gamma=\left(\begin{smallmatrix}a&b'\\c&d'\end{smallmatrix}\right)\in\Gamma_\ell\), write \(T_x:z\mapsto z+x\).
If \(j\equiv i d'/a\pmod\ell\), then \(T_{i/\ell}\gamma T_{-j/\ell}\in G\) has lower-right entry \(d'-cj/\ell\equiv d'\pmod N\).
Thus the average defining depletion transforms with the original character on \(\Gamma_\ell\).
By Lemmas~\ref{lem:nonzero-depletion} and~\ref{lem:complex-periods}, on restriction to \(\Gamma(4N\ell^2)\) the functions \(B,B',Z\) are algebraically independent over \(\C(X(\Gamma_\ell))\).
Here $A_f$ is nonzero and algebraic over $\C(u)$.
The equations are
\begin{equation}\label{eq:effsystem}
 (DB')'=4B,\qquad Z'=\frac{A_f'}{A_f}Z+
       \frac{2}{D}\frac{A_f g}{B^k}B^d .
\end{equation}
The coefficients belong to $\C(X(\Gamma_\ell))$ by their transformation laws.

Over \(F\), delete the fibers of \(0,1/16,\infty\) from both modular curves.
Their coordinate rings are finite and torsion-free over the principal ideal domain \(F[u,1/D]\).
Choose free bases \(e_1,\ldots,e_m\) on \(X(\Gamma)\) and \(E_1,\ldots,E_b\) on \(X(\Gamma_\ell)\).
Multiplying by a power of the unit \(u\) makes all basis elements regular above zero.
Lemma~\ref{lem:cusp-integrality} applies to these modular functions at the marked width-two cusp.
After a fixed integer scaling, the marked expansions in \(t\), and hence in \(u\), are integral.
The elements and their conjugates are holomorphic on the complex \(t\)-disk.

For \(r\ge1\) take the columns
\[
 u^n E_\nu B^i(B')^v Z^j,\qquad 1\le\nu\le b,\quad
 i+v=d(r-j),\quad 0\le j\le r,\quad 0\le n\le H .
\]
At \(n=0\) there are
\[
      c=b\sum_{j=0}^r \bigl(d(r-j)+1\bigr)=\tfrac b2(r+1)(dr+2)
\]
columns, linearly independent over \(\C(u)\) by the complex independence proved above.
Their span is closed under differentiation by \eqref{eq:effsystem}.
There is a nonzero minor $\Delta_H$ on the first $T=c(H+1)$ successive rank-increasing rows, the last of index $v_T\le cH+O_r(1)$ by Lemma~\ref{lem:pivot}.
Indeed the differential system over the upper curve is triangular in $j$, with diagonal blocks the symmetric powers of the Legendre system multiplied by $A_f^j$.
Variation of constants integrates convergent Puiseux series times polynomials in $\log u$ at the cusp, preserving their finite principal parts.
After finite ramification restriction of scalars is a direct sum of conjugates by an algebraic change of basis, so the system and its inverse fundamental matrix have the required local expansions.

At each place above \(\ell\), the section in Lemma~\ref{lem:effequation} pulls every \(E_\nu\) back to \(\mathcal O(\Omega_\Gamma)\) with its marked expansion.
By \eqref{eq:ordinary-primitive}, \(Z\) is a homogeneous polynomial of degree \(d\) in \(B,B'\) over \(\mathcal O(\Omega_\Gamma)\) on the marked collar.
Since finite morphisms commute with affinoid base change, $e_1,\ldots,e_m$ form an $\mathcal O(\Omega_s)$-basis of $\mathcal O(\Omega_\Gamma)$.
Thus at $n=0$ all columns lie in the $\mathcal O(\Omega_s)$-span of
\[
     e_\mu B^{dr-v}(B')^v,\qquad 1\le\mu\le m,\quad 0\le v\le dr ,
     \qquad h=m(dr+1).
\]
These Taylor series converge on the open unit disk at $\ell$.

Take \(H=\lfloor(2\lfloor X\rfloor-C_r)/c\rfloor\) with \(C_r\) large enough that \(v_T\le2\lfloor X\rfloor\).
Since \(q=t^2\) and \(A_f\) is regular at the marked cusp with integral coefficients, the coefficients of \(Z=A_fJ_g\) through degree \(2\lfloor X\rfloor\) lie in \((\mathfrak d_X(J_f)\OO_F)^{-1}\). The integral change from \(t\) to \(u\) preserves this bound.
The remaining factors have integral Taylor coefficients and \(j\le r\), so
\[
 \Delta_H\in(\mathfrak d_X(J_f)\OO_F)^{-rT},
 \qquad h^{(S)}(\Delta_H)\le rT L_X,
\]
where \(S\) is the set of all places above \(\ell\).
Here normalized ideal norms are unchanged by extending the coefficient field.
Apply Proposition~\ref{prop:minor-height} with \(A=c\), \(R=\ell^s\) and \(\alpha_S=1\).
Since \(X/H\to c/2\), letting \(s\uparrow1/(\ell+1)\) gives
\begin{equation}\label{eq:rawbound}
 \frac{rc}{2}\,\liminf_{X\to\infty}L_X/X
 \ge\frac{\log\ell}{2(\ell+1)}
       \left(\frac{c}{ah}-1\right)-1-4\log(1+\sqrt{\pi c}).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:uniformweak}]
The two dimensions satisfy
\[
      \frac{c}{h}\ge \tfrac12\ell(\ell+1)(r+1),\qquad c\le bk(r+1)^2 .
\]
As \(a\le\ell\), the right side of \eqref{eq:rawbound} is at least
\(\tfrac14(r+1)\log5-O(\log(2bk)+\log(r+1))\), with effective absolute implied constants.
For \(r\) a sufficiently large constant multiple of \(\log(2bk)\), this exceeds \(r/4\), giving
\[
      \liminf_{X\to\infty} L_X/X\ge\frac1{2c}\gg\frac1{bk\log^2(2bk)} .
\]
Chebyshev's lower bound \(\sum_{p\le x}\log p\gg x\) gives a prime \(5\le\ell\ll\log(2N)\) coprime to \(N\), with an effective constant \cite[Theorem 10]{RS62}.
Now use \(b=m\ell(\ell+1)\) and \(m\le N^2\).
\end{proof}

\subsection{Passage to an arbitrary cusp}
\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
At the chosen cusp write \(h(z)=(g|_k\sigma)(wz)\) on \(\Gamma_1(wL)\) as in Lemma~\ref{lem:cusp-integrality}, taking \(\Gamma(L)\) in the kernel of the conjugated character.
The weight-\(k\) slash at \(\sigma\) satisfies \(\sigma^*\omega_g=\Sym^d(\sigma)\omega_{g|_k\sigma}\). This identity, \eqref{eq:pullback-periods} for the dilation, and injectivity of finite-index restriction give \([\omega_h]=0\) if and only if \([\omega_g]=0\).
The marked expansions satisfy \(J_g=wJ_h\) with identical indices, so their logarithmic denominators, rational or normalized ideal, differ by at most \(\log w\).
If \([\omega_h]=0\), choose a Bol preimage by Lemma~\ref{lem:bol-kernel}.
It lies in \(\Delta^{-a}M_{2-k+12a}(\Gamma_1(wL))\) for some \(a\).
In an integral Fourier basis of the numerator space the equations \(\theta^{d+1}H=h\) are linear over the coefficient field.
A finite set of rows spans the augmented row space, so there is a preimage over the same field with bounded denominators.
Then \(J_h=\theta^dH\) up to its constant term, which gives \textup{(3)}\(\Rightarrow\)\textup{(2)}\(\Rightarrow\)\textup{(1)}.

If \([\omega_g]\ne0\), apply Proposition~\ref{prop:uniformweak} to \(h\) on \(\langle-I,\Gamma_1(wL)\rangle\) with the parity character.
Since \(D_X\) belongs to the denominator ideal, its logarithm dominates the normalized logarithmic norm.
The normalized rates for the two primitives agree, proving the uniform bound and \textup{(1)}\(\Rightarrow\)\textup{(3)}.
For \(\Gamma_0(N)\) at infinity with period one, apply Proposition~\ref{prop:uniformweak} directly with \(m\le\Psi(N)\) to obtain \eqref{eq:uniformgap}.
\end{proof}

The same dichotomy holds for \(J^{(j)}=\sum_{n\ne0}(w/n)^jb_nQ^n\), \(1\le j\le k-1\).
In the zero-class case these are derivatives of a Bol preimage up to a constant, and \(\theta^{j-1}J^{(j)}=J_g\) costs at most the fixed denominator \(w^{j-1}\) in the other case.
For the weakly holomorphic case of \cite[Conjecture~5.1]{BDM24}, take trivial character, weight \(k>2\), zero constant term and algebraic Fourier coefficients at infinity. Pass to a width-one expansion as in the proof of Lemma~\ref{lem:cusp-integrality}, and clear the cusp poles by a power of \(\Delta\). A finite set of Fourier coefficients of the resulting holomorphic form determines its coordinates in the integral Fourier basis, since the Fourier expansion map is injective. These coordinates lie in a single number field, which also contains the original coefficients after division by the power of \(\Delta\).

Magneticity in \cite[Definition~2.1]{BDM24} is equivalent to depth one, since multiplication by \(n^{j-1}\) takes the coefficients at depth \(j\ge1\) to those at depth one. The fixed period factor in \eqref{eq:primitive} therefore identifies magneticity with bounded denominators of \(J_g\).
There are no interior residues. Evaluation on the covector \((-Y,X)^d\) gives the period integrand \(g(z)(X-zY)^d\,dz\) and sends the left action of \(\gamma^{-1}\) to the right action of \(\gamma\) in \cite[(5.1)--(5.2)]{BDM24}. The two period classes thus vanish under the same condition, and Theorem~\ref{thm:criterion} proves the equivalence.
\section{Ordinary primes}\label{sec:primes}

For a normalized newform, Hecke multiplicativity turns the denominator bound of Theorem~\ref{thm:criterion} into a count of ordinary primes.
The coefficients \(a_n\) are algebraic integers \cite[Corollary 12.4.5]{DI95}.
Write \(\mathfrak d_X\) for the denominator ideal of \(J_f=\sum_{n\ge1}(a_n/n)q^n\), so \(\mathfrak d_X\cap\Z=D_X(J_f)\Z\).

\begin{proposition}\label{prop:firstlayer}
As \(X\to\infty\),
\begin{equation}\label{eq:weightedden}
 \log D_X(J_f)=\sum_{\substack{p\le X\\p\in S_f}}\log p+O_f(\sqrt X),
 \qquad \frac{\log\mathrm N\mathfrak d_X}{[K:\Q]}=\sum_{p\le X}w_f(p)\log p+O_f(\sqrt X).
\end{equation}
After division by \(X\), their lower limits are \(\underline\delta(S_f)\) and the lower mean of \(w_f(p)\) over the primes, respectively.
\end{proposition}
\begin{proof}
For \(\sqrt X<p\le X\), \(p\nmid N\operatorname{disc}(K)\), every index divisible by \(p\) is \(pm\) with \(p\nmid m\).
Since \(a_{pm}=a_pa_m\) and \(a_1=1\), the exponent of \(\lambda\mid p\) in \(\mathfrak d_X\) is \(\mathbf1_{\{v_\lambda(a_p)=0\}}\).
Intersection with \(\Z\) and normalized norm therefore give the weights \(\mathbf1_{S_f}(p)\) and \(w_f(p)\).
The least common multiple of the integers up to \(X\) belongs to \(\mathfrak d_X\), so each prime contributes at most \(\log X\) to either logarithm.
The primes up to \(\sqrt X\) and the finitely many excluded primes contribute \(O_f(\sqrt X)\) in total.
For any \(0\le w(p)\le1\), the prime number theorem gives
\[
 0\le\sum_{p\le X}w(p)(\log X-\log p)
 \le\pi(X)\log X-\sum_{p\le X}\log p=o(X),\qquad \pi(X)\log X\sim X.
\]
This proves the assertions about the lower limits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
A nonzero newform has nonzero Eichler class by Lemma~\ref{lem:bol-kernel}.
Proposition~\ref{prop:firstlayer} and Theorem~\ref{thm:criterion} give \eqref{eq:densityidentity} and \eqref{eq:uniformdensity} in every weight, since \(w_f(p)\le\mathbf1_{S_f}(p)\).
In weight two we use the norm argument of Suh \cite[proof of Theorem 4.1.1(2)]{Suh20}.
For \(p\nmid N\operatorname{disc}(K)\) and \(a_p\ne0\), integrality and the Ramanujan--Petersson bound for all conjugates \cite{Del74} give
\[
 p^{1-w_f(p)}\le |\mathrm N_{K/\Q}(a_p)|^{1/[K:\Q]}\le 2\sqrt p,\qquad
 w_f(p)\ge\frac12-\frac{\log2}{\log p}.
\]
Indeed each nonordinary place with residue degree $f_\lambda$ contributes at least $f_\lambda$ to the $p$-adic valuation of the norm.
For a non-CM form, $a_p\ne0$ on a set of density one by \cite[Definition 3.1 and Lemma 3.2]{Gee09}.
Hence the lower mean of \(w_f(p)\) is at least \(1/2\).
For a CM form of weight \(k\ge2\), let \(\phi\) be the algebraic Hecke character of infinity type \(k-1\) giving \(f\) \cite[Proposition~4.4 and Theorem~4.5]{Rib77}. Away from the finitely many bad primes and primes dividing the conductor of \(\phi\), inert primes have \(a_p=0\), and at \(p=\mathfrak p\bar{\mathfrak p}\) one has \(a_p=\phi(\mathfrak p)+\phi(\bar{\mathfrak p})\).
Let \(r\) be the exponent of the ray class group modulo the conductor, and take a number field \(E\) containing \(K\), the CM field and the values of \(\phi\). Use the embedding of the CM field for which \(\phi((\alpha))=\alpha^{k-1}\) when \(\alpha\equiv1\) modulo the conductor. Since each of \(\mathfrak p^r\) and \(\bar{\mathfrak p}^{\,r}\) has such a generator,
\[
 \phi(\mathfrak p)^r\OO_E=(\mathfrak p\OO_E)^{r(k-1)},\qquad
 \phi(\bar{\mathfrak p})^r\OO_E=(\bar{\mathfrak p}\OO_E)^{r(k-1)} .
\]
Their supports partition the primes of \(E\) above \(p\). At each such prime exactly one summand of \(a_p\) is a unit and the other has positive valuation. Thus \(a_p\) is a unit at every place of \(K\) above \(p\).
The split primes have density $1/2$ and give $w_f(p)=1$.
The mean of \(w_f(p)\) is therefore \(1/2\) for CM forms.
\end{proof}

For a general newform, the analogue of the denominator condition considered for \(\Delta\) in \cite[\S15.5]{CDT24} is as follows. Put \(\Lambda_n=\operatorname{lcm}(1,\ldots,n)\).
There is no positive integer \(A\) for which \(A^n\Lambda_n^{k-2}a_n/n^{k-1}\) belongs to \(\OO_K\) for every \(n\ge1\).
Indeed, by Theorem~\ref{thm:ordinary} we may choose \(p\in S_f\) prime to \(A\). At an ordinary place \(\lambda\mid p\), both \(A\) and \(a_p\) are units and \(v_\lambda(\Lambda_p)=1\), so
\[
 v_\lambda\!\left(A^p\Lambda_p^{k-2}\frac{a_p}{p^{k-1}}\right)
       =(k-2)-(k-1)=-1.
\]
\section{The differential equation of an integral component}\label{sec:integral}
We reduce an integral component to finitely many weight-zero branches with rational Fourier coefficients and unipotent monodromy at the cusps.
Write \(x=\lambda(\tau)/16\), \(b=\vartheta_3(\tau)^2\), \(b_x=db/dx\), and \(C=X(\Gamma(M))\) for \(4\mid M\).
The reduction uses the following proposition, whose graded and extension steps are proved in Sections~\ref{sec:algapp} and~\ref{sec:extensions}, respectively.
\begin{proposition}\label{prop:marked}
Let \(g\) be holomorphic on \(\mathfrak H\), and suppose that the functions \(g\circ\gamma\), \(\gamma\in\Gamma(2)\), span a finite-dimensional complex vector space.
At each cusp suppose these functions have convergent Laurent expansions, with finite principal parts, polynomial of degree at most \(r\) in \(\log t\), where \(t=e^{2\pi iz/M}\) in a cusp coordinate \(z\), and \(4\mid M\).
If the specified branch of \(g\) at infinity belongs to \(\mathbb Z[[t]][t^{-1}]\otimes\mathbb Q\), then
\[
                        g\in \C(C)[b,b_x]_{\le r}.
\]
The subscript denotes total polynomial degree.
\end{proposition}

\begin{proof}[Reduction of Theorem~\ref{thm:integral} to Proposition~\ref{prop:marked}]
Scale the nonzero component \(F_j\) so that its coefficients are algebraic integers, and put \(g=b^{-k_0}F_j\).
On \(\Gamma(2)\), \(b\) has the character \(\varepsilon\) of \S\ref{sec:parameters}.
Jacobi's product and \eqref{eq:theta-mark} give \(b\in1+q_2\Z[[q_2]]\) with no interior zero, so \(g\in\overline{\Z}[[x]]\).
The orbit span \(W\) is contained in the span of the entries of \(b^{-k_0}F\).
At each cusp a basis column of \(W\) has the form \(s^Ah(s)\), where \(s\) is its width-two parameter and \(2\pi iA\) is a logarithm of its monodromy.
Indeed \(h\) is single-valued and of at most power growth since the cusp transforms of \(b\) are theta constants squared times roots of unity and \(F\) satisfies the growth condition.
Thus \(h\) is meromorphic at zero.

The Wronskian operator for \(W\) in \(d/dx\) has coefficients in \(\C(x)\), since the Wronskian quotients are single-valued and meromorphic at the cusps.
Indeed the factor \(\det s^A\) cancels by \(\partial_s(s^Ah)=s^A(\partial_s+A/s)h\).
Its order \(\dim W\) is minimal, since every annihilator of \(g\) kills its entire orbit.
As \(g\in\overline{\Q}[[x]]\), every automorphism of \(\C/\overline{\Q}\) fixes its unique monic minimal operator \(L\).
Thus \(L\) is defined over a number field.
Clearing denominators gives \(\sum_{j=0}^a x^j Q_j(x\partial_x)g=0\) with \(Q_0\ne0\).
For \(g=\sum c_nx^n\), the recurrence
\begin{equation}\label{eq:euler-recursion}
 Q_0(n)c_n=-\sum_{j=1}^a Q_j(n-j)c_{n-j},\qquad c_i=0\quad(i<0),
\end{equation}
determines every coefficient past the last nonnegative integral root of \(Q_0\).
Adjoining the finitely many initial coefficients to a field of definition of \(L\) gives a number field \(K\) with \(g\in\mathcal O_K[[x]]\).

All solutions of \(L\) have moderate growth at the cusps and are holomorphic elsewhere on the upper half-plane.
Thus \(L\) is regular singular, and its Fuchs pole-order bounds persist under every embedding \(\sigma:K\hookrightarrow\C\) \cite[II, (1.9) and Theorem 1.19]{Del70}.
At any interior apparent singularity, extend \(\sigma\) to an automorphism of \(\C\) and apply it coefficientwise to a local holomorphic basis.
This gives a full basis of formal Taylor solutions of the conjugate equation at the conjugate point.
They converge because in a local parameter the Fuchs bounds give \(\deg Q_j\le\deg Q_0\) in the Euler recurrence \eqref{eq:euler-recursion}, whose finitely many coefficient ratios are therefore bounded for all sufficiently large indices.
In particular the conjugate marked Taylor series \(g^\sigma(x)\) converges at zero and continues holomorphically to \(\HH\), with finite-dimensional orbit and at most power growth at the cusps.
All coefficient conjugates now satisfy exponential bounds, so \(g(x)\) is a \(G\)-function.
Its minimal annihilator has rational local exponents \cite[Theorems 3.2--3.4 and their corollary]{And00}, as do its conjugates.

Choose a multiple \(M\) of four such that every width-\(M\) cusp monodromy on these solution spaces is unipotent.
Factoring out \(t^{(2\pi i)^{-1}\log U}\) for each such matrix \(U\) leaves meromorphic functions, so all cusp expansions have logarithmic degree at most \(\dim W-1\).
Expand \(g=\sum_i\alpha_i g_i\) in a rational basis of \(K\).
Each \(g_i\) is a trace against the dual basis and so is a linear combination of the conjugates just considered, with bounded rational Fourier denominators.
They satisfy the hypotheses of Proposition~\ref{prop:marked} with the same \(M\) and logarithmic degree bound \(\dim W-1\).
\end{proof}
\section{The graded constituents of the differential equation}\label{sec:algapp}
We show that every simple constituent of the differential equation of the rational branch \(g\) in Proposition~\ref{prop:marked} is a symmetric power of the Legendre connection.

In the variable \(z=2\tau/M\), put \(t=e^{\pi iz}\) and use the Legendre coordinate and period \(u=\lambda(z)/16\), \(B=\vartheta_3(z)^2\) of Section~\ref{sec:parameters}, with \(D=u(1-16u)\) and prime denoting \(d/du\).
Conjugation by \(\operatorname{diag}(2/M,1)\) takes \(\Gamma(M)\) into \(\Gamma(2)\), and translation by \(M\) in \(\tau\) becomes translation by two in \(z\).
Thus \(u\) defines a finite map \(C\to\mathbb P^1\) ramified only over cusps.
Take the rational Fourier model of \(C\), with function field \(k=\mathbb Q(C)\subset\mathbb Q((t))\).
Fix weakly holomorphic generators \(y_1,\ldots,y_m\) of \(k/\Q(u)\) with bounded rational Fourier denominators \cite[Lemmas~4.2.2--4.2.3]{CDT25}.
The marked place has residue field \(\mathbb Q\), and \(u=t+O(t^2)\) is both an integral change of parameter and a uniformizer in \(k\).
In particular \(k/\mathbb Q(u)\) has a basis of monomials in such generators.

Let \(H\) be the Legendre connection of \eqref{eq:criterion-leg}, with period columns \((B,B')^t\) and \((zB,(zB)')^t\).
Its monodromy on a finite-index level contains powers of opposite unipotents and is Zariski dense in \(S=\mathrm{SL}_2\). By Schlesinger's theorem the Picard--Vessiot group over \(\C(u)\) is \(S\) \cite[Proposition~1.3.27]{Sin08}.
After base change to \(\C(C)\) the group still contains the dense monodromy on that curve, so it is again \(S\).
The solution field is generated by \(B,B',z\) over \(\C(C)\) and has transcendence degree \(\dim S=3\) \cite[Corollary~1.3.21(1)]{Sin08}.
Thus \(B,B'\) are algebraically independent.
The transformation laws give \(b/B\in\C(C)^\times\).
Differentiation of \(b=(b/B)B\) and \(b_x=b'/x'\), with \(x'\in\C(C)^\times\), give an invertible linear change between \((b,b_x)\) and \((B,B')\) over \(\C(C)\).
\subsection{Integral Taylor determinants}
We shall use tuples \(f=(f_1,\ldots,f_s)\) of rational power series in \(u\), holomorphic on the complex \(t\)-disk and of finite continuation rank on a finite-index modular curve, with regular-singular cusp expansions of rational exponents.
When necessary we multiply by a fixed power of \(u\) to remove a principal part.
Their Wronskian operators on the curve, restriction of scalars to the line, and rational descent by coefficient comparison give regular-singular systems over \(\mathbb Q(u)\).
In taking a scalar minimal equation, regular singularity persists under differential subquotients.

Recall the field \(\mathcal G_p\) of Section~\ref{sec:determinant}.
If the tuple \(f\) has bounded denominators, Theorem~\ref{thm:det} gives, at every prime, including the divisors of the level,
\begin{equation}\label{eq:gaussrank}
 \operatorname{trdeg}_{\mathcal G_p}\mathcal G_p(f)
       =\operatorname{trdeg}_{\mathbb Q(u)}\mathbb Q(u,f).
\end{equation}
Indeed rational coefficient comparison preserves independence of a transcendence basis over \(\C(u)\), while bounded denominators give convergence on each open \(p\)-adic unit disk.
A dependence of that basis over \(\mathcal G_p\) contradicts Theorem~\ref{thm:det}.

\begin{lemma}\label{lem:varying-reduction}
Suppose \(f\) is integral and write \(e=\operatorname{trdeg}_{\mathbb Q(u)}\mathbb Q(u,f)\).
Let \(\mathcal E\) be the set of primes under consideration.
Suppose that at each such prime the marked reduction of \(f\) lies on a horizontal geometric component of relative dimension at most \(e-2\) over the \(u\)-line, isolated on an open set by a bounded number of equations of bidegrees \((O_f(p),O_f(1))\) in \((u,f)\).
Then \(\sum_{p\in\mathcal E}(\log p)/p<\infty\).
\end{lemma}
\begin{proof}
Choose a \(\mathbb Q(u)\)-basis from the monomials of degree at most \(n\) in \(f\), multiply each by \(1,u,\ldots,u^n\), and take the first successive independent Taylor rows.
The resulting integral determinant \(J\ne0\) has size \(T\ge(n+1)\binom{n+e}{e}\).
Its last row index \(v_T\) is polynomially bounded in \(n\) by the symmetric-power estimate of Lemma~\ref{lem:pivot}.
We need the Archimedean estimate
\begin{equation}\label{eq:heightJ}
                        \log |J|\ll_f Tn\log(2+n).
\end{equation}
Choose \(a\ge1\) so large that \(\Delta(z)^a\) times any of the entries or the constant generator decays at every cusp in every component of the finite continuation representation.
Such an \(a\) exists by the cusp expansion hypothesis.
Induction from the finite-index group makes the resulting functions components of a holomorphic logarithmic vector-valued modular form of weight \(12a\) for the full group.
Some power of its translation acts cuspwise with roots of unity as eigenvalues.
The Fourier coefficient bound of Knopp and Mason \cite[Theorem 3.6]{KM12} applies.
Summing the polynomial coefficient bounds on a bounded real strip (where the finitely many logarithmic powers are bounded as \(|t|\uparrow1\)) gives \(O_f((1-|t|)^{-C_f})\) for the cleared entries.
The theta series \(uB^2,B^2\) satisfy the same polynomial bound by \eqref{eq:thetabound}.
Change from \(u\) to \(t\) and multiply every column by \(\Delta^{an}B^{2n}\).
These operations preserve the signed first-pivot determinant and shift its row numbers by \(2an\), since the remaining change is unitriangular with diagonal one.
Apply Cauchy's inequality at radius \(1-(2+n+v_T+2an)^{-1}\).
Each resulting entry is bounded by \(\exp(O_f(n\log(2+n)))\).
The determinant estimate \eqref{eq:heightJ} follows since \(T\) is polynomial in \(n\).

Take the reduced closure of the chosen geometric component in \(\mathbb P^1\times\mathbb P^s\).
It has dimension at most \(e-1\) and Segre degree \(O_f(p)\).
Indeed, after bihomogenization take generic combinations cutting properly at its generic point.
In the intersection product a cutting divisor has class bounded coefficientwise by \(O_f(p)A+O_f(1)B_1\), where \(A\) and \(B_1\) are the pullbacks of the hyperplane classes from \(\mathbb P^1\) and \(\mathbb P^s\), respectively, and \(A^2=0\).
Intersect with the requisite power of \(A+B_1\), retaining the component in the effective cycle, to obtain the degree bound.
Chardin's Hilbert-function bound \cite[p.~306]{Cha89} now bounds the rank of the reduced columns by \(O_f(p(n+1)^{e-1})\), since they are restrictions of Segre forms of degree \(n\).
Extending residue constants does not change the rank. Since \(T\ge(n+1)\binom{n+e}{e}\),
\[
 \frac{\operatorname{rank}(\text{reduced columns})}{T}
 \ll_f \frac{p(n+1)^{e-1}}{(n+1)\binom{n+e}{e}}
 \ll_f \frac{p}{(n+1)^2}.
\]
Choose \(n=\lceil C_f\sqrt X\rceil\) with \(C_f\) sufficiently large. The rank is then at most \(T/2\) simultaneously for all the indicated primes \(p\le X\).
At least \(T/2\) Smith factors of the same integral minor are divisible by each such \(p\), giving
\[
 \frac{T}{2}\sum_{\substack{p\le X\\p\in\mathcal E}}\log p
      \le\log|J|\ll_f Tn\log(2+n).
\]
Thus \(\sum_{p\le X,\,p\in\mathcal E}\log p\ll_f\sqrt X\log(2X)\), and partial summation gives the assertion.
\end{proof}

\subsection{The Hasse polynomial and the graded factors}
Let \(V\) be the minimal differential system for \(g\) over the marked curve.
In companion coordinates its designated column is \(v=(g,g',\ldots,g^{(n-1)})^t\).
Its rank is the dimension of the continuation span on this curve.
The Wronskian argument in Section~\ref{sec:integral} identifies its full solution space with the span of continuations of the designated solution.
The rational Fourier model and the uniqueness of the monic minimal operator again give descent to \(k\), since the designated solution has rational coefficients.
In particular the entries of \(v\) are independent over \(k\).
Put \(F_0=k(v,B,B')\).
We use the following consequence of the scalar unbounded denominators theorem.
Let \(h\in K((u))\) be algebraic over \(K(u)\) for a number field \(K\), with a single-valued meromorphic continuation on \(\HH\) and on each finite-place marked disk \(|u|<1\).
If every conjugate of \(T^M\) in \(\mathrm{SL}_2(\Z)\) fixes \(h\) in the \(\tau\)-variable, then
\begin{equation}\label{eq:scalarlevel}
                              h\in \C(C) .
\end{equation}
Indeed choose a nonzero \(c(u)\in\mathcal O_K[u]\) making \(ch\) integral over \(\mathcal O_K[u]\), for instance the leading coefficient of a nonzero equation for \(h\) over this ring.
The monic equation excludes interior poles of \(ch\) at every place.
On each finite-place disk of radius \(r<1\) it gives \(\|ch\|_r\le1\), since otherwise the leading term strictly dominates.
Thus \(ch\in\mathcal O_K[[u]]\), and \(u(t)\) preserves integrality.
Algebraicity gives a finite-index stabilizer and meromorphic expansions at its cusps.
Every width-\(M\) cusp loop fixes both \(h\) and \(u\in \C(C)\), so the cusp widths of \(ch\) divide \(M\).
The fixed-level scalar theorem gives \(ch\in \C(C)\), hence \(h\in \C(C)\) \cite[Definition 4.2.1, \S6.3, and Remark 6.3.1]{CDT25}.

\begin{lemma}\label{lem:relative}
The field \(k\) is relatively algebraically closed in \(F_0\), and the assertion persists over the complex modular function field.
\end{lemma}
\begin{proof}
The elements of \(F_0\) are fractions of Laurent series with bounded denominators, hence meromorphic on each marked finite-place disk.
Let \(y\in F_0\) be algebraic over \(k\), hence over \(\mathbb Q(u)\).
For every cusp loop \(P=\sigma T^M\sigma^{-1}\), translating the coordinates of \(v\) and of the first period column by \(P^l\) gives polynomials in \(l\) by unipotence.
An element of finite orbit expressed rationally in these coordinates is fixed by \(P\), since a rational function on the integers with finite range is constant.
Now \eqref{eq:scalarlevel} gives \(y\in \C(C)\), hence \(y\in k\) by its rational Fourier expansion.
The extension \(F_0/k\) is regular.
After extending constants, the natural realization in complex germs is faithful by rational Taylor coefficient comparison.
Geometric integrality gives the assertion over \(\C(C)\).
\end{proof}

\begin{proposition}\label{prop:mult}
The connection \(V\) has a filtration over a number field with simple complex constituents \(Q=\Sym^aH\otimes \mathcal T\).
Each \(\mathcal T\) extends over the compact curve without singularities and has zero \(p\)-curvature at all places above primes outside a set \(\mathcal E\) with \(\sum_{p\in\mathcal E}(\log p)/p<\infty\).
\end{proposition}
\begin{proof}
Let \(G\) be the joint Picard--Vessiot group of \(V,H\), projecting onto the Legendre group \(S\).
Let \(U\) be the unipotent radical of \(G^\circ\), let \(I\) be its augmentation ideal on the solution representation, and put \(V_j=I^jV\).
Choose a Levi subgroup of \(G^\circ\) \cite[25.49]{Mil17}.
Exactly one simple factor of the simply connected cover of its derived group maps onto \(S=\mathrm{SL}_2\), and maps isomorphically since \(S\) is simply connected.
This gives a section \(S\to G\).
Its image in \((G/U)^\circ\) is the unique almost simple normal factor projecting onto \(S\).
The kernel \(R_0\) of \(G/U\to S\) therefore normalizes this factor and acts trivially on it by conjugation.
Thus \(G/U=S\times R_0\), and the quotients \(V_j/V_{j+1}\) are semisimple.
These representations and maps may be chosen over a number field.
Normalize fundamental solutions at an ordinary algebraic point.
Their Taylor coefficients are algebraic, so finite coefficient comparison descends the polynomial relations in each bounded degree.
Over \(\overline{\Q}\) take the radical filtration, its semisimple decomposition and an equivariant projection
\[
           \pi:V_j\longrightarrow Q=\Sym^aH\otimes \mathcal T
\]
through a simple summand, with \(\mathcal T\) irreducible for \(R_0\).
The tensor correspondence realizes these choices as differential subquotients and maps \cite[Theorem 2.11]{DM82}, all defined over a finite extension.

Let \(Z\) be the joint relation variety over \(k\) of the marked columns \(v\) and \((B,B')^t\), with the zero period column removed, and write \(Z_l\) for the fiber of its period direction \(l\in\mathbb P(H)\).
Put \(e=\operatorname{trdeg}_k F_0\), the dimension of \(Z\) over \(k\) and hence of the geometric generic fiber of its model over the coefficient curve.
After adjoining the chosen number field to \(k\), take a point of the Picard--Vessiot torsor over an algebraic closure.
This point identifies \(Z\) with an open subset of the marked orbit closure, integral by Lemma~\ref{lem:relative}.
Fix a line \(l_0\).
The opposite unipotent subgroup of \(S\) identifies the inverse image of the affine chart through \(l_0\) with \(\mathbb A^1\times Z_{l_0}\), so \(Z_{l_0}\) is integral of dimension \(e-1\).
Let \(W_l\) be the span of the \(v\)-coordinates on \(Z_l\).
Cyclicity gives \(\sum_l W_l=V\), and \(U\) preserves each \(W_l\), so \(\sum_l(W_l\cap V_j)=V_j\) by applying \(I^j\).
By transitivity \(\pi(W_{l_0}\cap V_j)\ne0\), and the inverse image of \(R_0\) fixes \(l_0\).
The subspace \(\pi(W_{l_0}\cap V_j)\) is therefore \(R_0\)-stable and contains \(h\otimes\mathcal T\) for some \(0\ne h\in\Sym^aH\), since \(R_0\) spans the full matrix algebra on \(\mathcal T\).
For a basis \(t_i\) of \(\mathcal T\), choose lifts \(x_i\in W_{l_0}\cap V_j\) of \(h\otimes t_i\) and express them as linear combinations of \(v\)-coordinates of finitely many points of \(Z_{l_0}\).

Use the fixed coordinates \((u,y_1,\ldots,y_m,v,B,B')\) to reduce these data.
Choose a fixed monomial basis of \(k/\Q(u)\) in the \(y_i\), containing \(1\).
By clearing the denominators of the multiplication table and of the \(y_i\) in this basis, and inverting the discriminant, we obtain a finite \'etale model of the coefficient curve with this basis after inverting a polynomial \(P(u)\) and finitely many rational primes.
Over this model, \(Z\) has fixed defining equations on the open where the period column is nonzero, after enlarging \(P\) to clear the denominators of the equations.
The torsor frame, the \(S\)-action and these points and identities are defined over a finite extension of the curve field.
On a finite cover of the model they spread out with \(\pi\) equivariant, \(h\ne0\), the \(t_i\) independent and \(Z_{l_0}\) geometrically integral of dimension \(e-1\), after shrinking \cite[Tags 0553, 0574 and 05F6]{Stacks}.
The finite map sends the discarded closed subset to a proper closed subset. After inverting a further polynomial in \(u\) and finitely many rational primes, every geometric generic point of the reduced curve lifts to the chosen open of the cover.
Above each such point, any line \(l=\gamma l_0\) with \(\gamma\in S\) has fiber \(\gamma Z_{l_0}\), and the translates \(\gamma x_i\) map to \(\gamma h\otimes t_i\).

Write \(\psi_V,\psi_H,\psi_{\mathcal T}\) for the \(p\)-curvatures on \(\partial_u\).
The marked reduction lies over the generic point of the curve since \(u\) remains transcendental, and its period line is \(l_p=[1:A'_p/A_p]\) by \eqref{eq:hasse-derivative}.
The horizontal period column and the horizontal determinant section \(D^{-1}\) give \(\psi_H l_p=0\) and \(\operatorname{tr}\psi_H=0\), so \(\psi_H\) is nilpotent.
If \(\psi_V\) kills all the \(v\)-coordinates on \(Z_{l_p}\), it kills the translates \(\gamma x_i\) for \(\gamma l_0=l_p\).
Functoriality then gives, for every \(t\) in the geometric fiber of \(\mathcal T\),
\[
 \mathrm d(\Sym^a)(\psi_H)(\gamma h)\otimes t
    +\gamma h\otimes\psi_{\mathcal T}(t)=0 .
\]
Quotienting the first factor by the line spanned by \(\gamma h\) shows that this line is invariant under \(\mathrm d(\Sym^a)(\psi_H)\).
This operator is nilpotent, since in a basis in which \(\psi_H\) is strictly upper triangular it lowers the exponent of the second basis vector in each symmetric monomial on which it acts nontrivially.
It therefore kills the invariant line, and the displayed identity gives \(\psi_{\mathcal T}=0\).
Thus if \(\psi_{\mathcal T}\ne0\), some row of \(\psi_V v=0\) cuts the integral \(Z_{l_p}\) properly, while the marked reduction satisfies every row by horizontality.
To bound the degrees of this equation, restrict scalars using the product of the monomial basis and the frame of \(V\).
In this basis the connection is \(\partial_u+M(u)\) with \(M(u)\) rational.
Enlarge \(P\) so that \(PM\) is a polynomial matrix.
If the \(j\)-th iterate on a basis vector is \(N_j/P^j\), then
\[
 N_{j+1}=P N'_j-jP'N_j+(PM)N_j .
\]
Thus \(\deg N_p=O(p)\). In characteristic \(p\), \(\partial_u^{[p]}\) vanishes on the separable curve field because it is a derivation vanishing on the base.
Applying the iteration to the frame vectors in the summand corresponding to \(1\) shows that the entries of \(P^p\psi_V\) are linear combinations of the fixed monomials in the \(y_i\) with \(u\)-polynomial coefficients of degree \(O(p)\).
The resulting curvature row and \(A_p B'-A'_p B=0\) have bidegrees \((O(p),O(1))\) in \(u\) and \((y_1,\ldots,y_m,v,B,B')\).

On the open where \(P(u)A_p(u)B\ne0\), the fixed curve and relation equations together with the Hasse equation give \(Z_{l_p}\) over the geometric generic point selected by the reduced \(y_i\).
The curvature row cuts this fiber properly. Since \(u\) remains transcendental in the marked reduction and the curve model is finite \'etale over the line on this open, a geometric component of the common zero locus containing that reduction is horizontal and has relative dimension at most \(e-2\).
Removing the other components isolates it near its generic point.
Multiply the entries of \((y_1,\ldots,y_m,v,B,B')\) by fixed integers and powers of \(u\) to obtain a single tuple in \(\Z[[u]]\).
This preserves its transcendence degree \(e\), since \(k/\Q(u)\) is finite.
On the open where \(u\ne0\) and the fixed integers are units the change is invertible. Substituting in the equations and clearing the resulting fixed powers of \(u\) preserves the bidegree bounds.
Lemma~\ref{lem:varying-reduction} now applies to the same integral tuple at every rational prime for which \(\psi_{\mathcal T}\ne0\) at some residue embedding. This gives the claimed exceptional set.

At each cusp the unipotent inertia determines the unique logarithmic lattice with nilpotent residue \cite[II, \S5]{Del70}.
Choose a number field over which the point, a local parameter \(s\) and a reference lattice \(\Lambda\) are defined.
For large \(b\) the desired lattice is represented by a subspace of \(s^{-b}\Lambda/s^b\Lambda\), whose Grassmannian point descends to that field since uniqueness makes it invariant under all automorphisms of \(\C\) over the field.
At a place of good reduction above \(p\notin\mathcal E\), the \(p\)-curvature vanishes on \(s\partial_s\) by Frobenius linearity. As \((s\partial_s)^{[p]}=s\partial_s\), its action on the reduced logarithmic lattice modulo \(s\) gives
\[
                    \bar N^{\,p}-\bar N=0 ,
\]
where \(\bar N\) is the reduction of the nilpotent residue \(N\).
For \(p>\operatorname{rank}(\mathcal T)\) we have \(\bar N^{\,p}=0\), so \(\bar N=0\).
Infinitely many such primes exist by the estimate on \(\mathcal E\), so \(N=0\).
At apparent singularities the regular extension already has zero residue.
\end{proof}

\subsection{Horizontal multiplicity spaces}
The independence of a single horizontal column at the Gauss point forces the whole system to have full radius on the generic disk.
Divided derivatives of algebraic dual sections then bound the Taylor coefficients at the marked cusp.

\begin{lemma}\label{lem:genphys}
At every finite place the systems \(V,H\) and their tensor subquotients have full radius on the generic open unit disk on the designated sheet.
For a horizontal solution \(y\) of \(\mathcal T\) with algebraic initial value at the marked cusp, and an algebraic dual section \(m\) with poles confined to other cusps, \(h=\langle m,y\rangle\) converges on \(|u|_p<1\).
\end{lemma}
\begin{proof}
Put \(E_p=\mathcal G_p k\) inside the Robba fraction field.
The map \(F_0\otimes_k E_p\to \mathcal G_p F_0\) is injective.
Indeed a finitely generated integral model of the regular field extension \(F_0/k\) remains integral after this base change by Lemma~\ref{lem:relative}.
The dimension of its actual image is unchanged by \eqref{eq:gaussrank} applied to \(v,B,B'\) and the fixed generators \(y_1,\ldots,y_m\), since \(k/\mathbb Q(u)\) and \(E_p/\mathcal G_p\) are finite.
A nonzero prime kernel in the integral affine model would lower the dimension.
Localization proves the claim, and adjoining algebraic constants preserves the argument at every embedding.

Choose \(e_1=1,\ldots,e_b\) in \(k\) forming a basis of \(E_p/\mathcal G_p\).
The entries \(e_i v_j\) are linearly independent over \(\mathcal G_p\), by the injection and independence of the \(v_j\) over \(k\).
They form a horizontal column in a rank-\(bn\) system over \(\mathcal G_p\), by expanding their derivatives in this basis.
Its coefficients are analytic after shrinking the neighborhood of the Gauss point.

Consider a horizontal column with coordinates in the fraction field of bounded Laurent series on an inner annulus, independent over \(\mathcal G_p\).
The boundary Gauss norm of a bounded series \(a\) is its coefficient supremum, is multiplicative and satisfies \(\|a^{(j)}/j!\|\le\|a\|\) by the binomial formula for integral exponents.
Take \(u_0\) to be the image of \(u\) in an algebraically closed complete extension of this fraction field.
Taylor expansion at \(u_0\) gives an analytic function on \(|u-u_0|<1\), also for fractions, since the constant term of each nonzero denominator dominates on every smaller closed disk.
The column therefore gives a horizontal section on the whole generic disk.

At the analytic stalk at the unit Gauss point, the Dwork--Robba decomposition writes the module as \(M_1\oplus\bigoplus_{s<1}M_s\), with all subsidiary radii of \(M_s\) equal to \(s\) there \cite[Lemma~5.4.1(a)]{Ked15}.
After extension of constants, the generic open disk and its boundary Gauss point lie over the original Gauss point, so this decomposition restricts to the disk. A nonzero projection of the horizontal column to \(M_s\) would give largest normalized radius one throughout the disk and hence at its boundary by continuity. For \(s<1\) this contradicts the boundary radius \(s\), which is unchanged by extending the constants \cite[Definitions~2.2.2, 5.3.3 and Theorem~5.3.8]{Ked15}.

Thus the horizontal column \(Y\) lies in \(M_1\) on the generic disk. If any \(M_s\) with \(s<1\) were nonzero, there would be a nonzero row \(\lambda\) over \(\mathcal G_p\) with
\[
                 \lambda|_{M_1}=0,\qquad \lambda(u_0)Y(u_0)=0.
\]
Evaluation at \(u_0\) is the chosen embedding of \(\mathcal G_p\), so this contradicts the linear independence of the coordinates. Since all boundary radii are one, the open-disk transfer inequality gives smallest radius one at the center \cite[display following Definition~4.3.11]{Ked15}.
Apply this observation to \((e_iv_j)\) and to \((B,B')\).
These entries belong to the fraction field of bounded Laurent series by the rational Fourier model of \(k\), the integrality of the marked series and \eqref{eq:criterion-leg}.
On the chosen sheet \(V\) embeds in the first system by \(y\mapsto(e_i y)_i\).
The smallest radius is preserved by duality, equals the minimum in an exact sequence and is at least the minimum on tensor products \cite[Remark 4.3.10]{Ked15}.
This gives the generic assertion for every tensor subquotient.

On the affine curve obtained by removing another cusp, lift the prescribed \(y(0)\) to an algebraic section \(w\) of \(\mathcal T\).
Put \(c_j=\langle(\nabla^\vee_{\partial_u})^jm,w\rangle/j!\).
The cover is unramified off the cusps and at the marked cusp, where \(\mathcal T\) is nonsingular by Proposition~\ref{prop:mult}.
Thus each \(c_j\) is a weakly holomorphic congruence modular function regular at the marked cusp.
Lemma~\ref{lem:cusp-integrality} gives bounded denominators for its expansion in \(t=e^{2\pi i\tau/M}\).
In the integral parameter \(u\), the \(j\)-th Taylor coefficient of \(h\) consequently satisfies
\[
             |[u^j]h|_p=|c_j(0)|_p\le\|c_j\|=|c_j(u_0)|_p .
\]
The right side is the norm of the \(j\)-th Taylor coefficient of the generic pairing with horizontal initial value \(w(u_0)\).
Full radius on the generic disk gives
\[
 \limsup_{j\to\infty}|c_j(u_0)|_p^{1/j}\le1.
\]
The coefficient bound then gives convergence at the marked cusp on \(|u|_p<1\) by the root test.
\end{proof}

\begin{proposition}\label{prop:horizontalT}
Each multiplicity connection \(\mathcal T\) is trivial over \(\C(C)\).
\end{proposition}
\begin{proof}
Choose all data of Lemma~\ref{lem:genphys} over a number field \(K\), and write \(h=\sum a_j u^j\).
The conjugate subquotients of the rational systems satisfy the same radius and curvature estimates in every residue embedding.
The model of \((C,u)\) over \(\mathbb Q\) identifies the marked cusp for all embeddings, so all conjugate sections are regular there.
At a good unramified place spread out the regular lattice, the marked \'etale parameter and the initial sections.
Then \(j!a_j\) is integral.
When the curvature vanishes, the covariant derivative \(\nabla^\vee_{d/du}\) carries the lattice into \(p\) times itself after \(p\) iterations, since \((d/du)^{[p]}=0\) on the \'etale chart.
Writing \(v(p)=1\), Legendre's formula gives
\[
 v(j!a_j)\ge\lfloor j/p\rfloor\quad(p\notin\mathcal E),\qquad
 -v(a_j)\le j\eta_p,\qquad
 \eta_p=\begin{cases}
  1/(p(p-1)),&p\notin\mathcal E,\\
  1/(p-1),&p\in\mathcal E .
 \end{cases}
\]
Indeed \(v(j!)-\lfloor j/p\rfloor=\sum_{i\ge2}\lfloor j/p^i\rfloor\).
Write \(d_p(X)=v_p(D_X(h))\).
For fixed \(p\), convergence on the marked open unit disk at every place above \(p\) gives \(d_p(X)=o(X)\) by the root test.
At the good unramified primes the preceding bound gives \(d_p(X)\le X\eta_p\), since the valuations are integral.
As \(\sum_p\eta_p\log p<\infty\), dominated convergence away from the finitely many bad primes gives
\[
                  \frac{\log D_X(h)}X=\sum_p\frac{d_p(X)}X\log p\longrightarrow0 .
\]
Delete all cusps of \(C\) except the marked one, and take the universal cover \(\pi\) of the resulting Riemann surface, based at that cusp.
The poles of \(u\) and of all conjugate dual sections lie among the deleted cusps, so \(u\) and all conjugate pairings lift to holomorphic functions there by nonsingularity of the connections.
The universal cover is the disk or the plane because \(u\) is nonconstant.
The natural map \(j\) from the filled \(t\)-disk to this surface satisfies \(j^{-1}(\text{marked cusp})=\{0\}\) and \((u\circ j)'(0)=1\).
It is noninjective since the level group strictly contains the stabilizer of that cusp.
In the disk case its lift \(\widetilde j\) fixing zero cannot be an automorphism, for then \(j\) would be a covering with a singleton fiber, hence injective.
The strict Schwarz lemma gives \(|(u\circ\pi)'(0)|=|\widetilde j'(0)|^{-1}>1\).
In the plane case dilation gives the same inequality.
A slight restriction gives a parametrization on a neighborhood of the closed unit disk with this strict inequality for every embedding.
Corollary~\ref{cor:complex-test} now makes \(h\) algebraic over \(K(u)\).
Trivial cusp inertia fixes \(h\) under every width-\(M\) cusp loop, so \eqref{eq:scalarlevel} gives \(h\in\C(C)\).
Taking a basis of initial values and a generic frame of dual sections now gives an invertible matrix of pairings over \(\C(C)\).
\end{proof}
\section{Splitting the extensions and recovering the weights}\label{sec:extensions}
We separate the weights in a Fourier primitive, use the resulting integrality criterion to split the remaining extensions, and recover the weights of the component from cusp translation.

\subsection{Separating different weights}
\begin{lemma}\label{lem:mixed}
Let \(h_1,\ldots,h_m\) be weakly holomorphic congruence forms of distinct weights \(k_i\ge2\), with coefficients in a number field at a common cusp and period.
If the first Fourier primitive of \(\sum_i h_i\) is integral outside a finite set of places, then \([\omega_{h_i}]=0\) for every \(i\).
\end{lemma}
\begin{proof}
Move the cusp to infinity and take a common principal level \(\Gamma(a)\subseteq\Gamma(4)\) killing the characters, with \(a\) divisible by the original period.
In the parameter \(s=e^{2\pi iz/a}\) this inserts zero coefficients and preserves the primitive.
Enlarge the number field to include the markings.
Fix a sufficiently large prime \(p\nmid a\) and any place above it, excluding the prescribed places, ramification and the fixed denominators of the forms.
Let \(K_p\) be the geometric function field of the marked component in characteristic \(p\).
The modular functions \(h_i/B^{k_i}\) reduce to elements of \(K_p\), so \(\bar h_i\in\bar B^{k_i}K_p\).
By \eqref{eq:criterion-leg} and \eqref{eq:hasse-derivative}, for \(v\in K_p\) one has
\[
 \bar B^{1-p}=A_p,\qquad
 \theta(\bar B^k v)=\tfrac12 u(1-16u)\bar B^{k+2}
            \left(v'+k\frac{A_p'}{A_p}v\right).
\]
Here \(d/du\) extends to the separable tame level cover.
Since \(\bar B^{2(p-1)}=A_p^{-2}\), the operator \(1-\theta^{p-1}\) preserves \(\bar B^k K_p\).
The cover is unramified at a simple supersingular zero of \(A_p\), so \(Y^{p-1}-A_p\), with root \(\bar B^{-1}\), is Eisenstein there.
Consequently \(1,\bar B^{k_1},\ldots,\bar B^{k_m}\) are independent over \(K_p\) for \(p-1>\max k_i\).
This gives the separation of weights modulo \(p-1\) in the present coordinates \cite[cf.\ Corollary~1.9]{Kat75}.

Since \(\theta(s^n)=(n/a)s^n\), the operator \(1-\theta^{p-1}\) retains exactly the indices divisible by \(p\).
Integrality of the primitive implies that every coefficient of \(\sum_i\bar h_i\) at a nonzero such index vanishes.
Hence \(\sum_i(1-\theta^{p-1})\bar h_i\) is constant, and independence forces each summand to vanish.
For \(\sqrt X<p\le X\) this cancels the entire \(p\)-part of every denominator through index \(X\) in each \(J_{h_i}\), since this holds at every place above \(p\).
The small primes contribute at most \(O(\sqrt X\log X)\) to \(\log D_X(J_{h_i})\) by Lemma~\ref{lem:cusp-integrality}, and the finitely many excluded primes contribute \(O(\log X)\).
Theorem~\ref{thm:criterion} now gives \([\omega_{h_i}]=0\) for each \(i\).
\end{proof}

\subsection{The unipotent kernel}
\begin{proposition}\label{prop:split-kernel}
The projection from the joint Picard--Vessiot group \(G\) of \(V,H\) to the Legendre group \(S=\mathrm{SL}_2\) is an isomorphism.
\end{proposition}
\begin{proof}
Its kernel \(U\) acts trivially on the graded factors by Proposition~\ref{prop:horizontalT}, so \(U\) is unipotent and \(G\) is connected.
If \(U\ne1\), let \(I\) be the image of the augmentation ideal of the group algebra of \(U\) on the solution representation.
Since \(U\) acts faithfully and \(I\) acts nilpotently, \(IV/I^2V\ne0\).
The quotient \(E=V/I^2V\) is then a nonsplit extension
\[
 0\longrightarrow D_1=IV/I^2V\longrightarrow E\longrightarrow D_2=V/IV\longrightarrow0
\]
of sums of symmetric powers of \(H\).
Its designated solution maps to a cyclic solution of \(D_2\), since the continuations of the original column span \(V\).
We may restrict to a fine principal level killing the theta character.
Finite-index restriction preserves the connected monodromy group.
Choose a number field of definition for the filtration and the graded identifications as in Proposition~\ref{prop:mult}.

Fill the apparent interior singularities by the zero-residue lattices, which descend by the uniqueness argument in Proposition~\ref{prop:mult} and preserve exact sequences in a local horizontal frame.
On the affine modular curve obtained by deleting the cusps, the surjection onto the projective module of sections of \(D_2\) splits as a map of vector bundles.
In the resulting connection matrix the off-diagonal form represents the extension class in \(H^1_{\rm dR}(\operatorname{Hom}(D_2,D_1))\).
The Clebsch--Gordan decomposition and the weakly holomorphic Bol quotient \cite[Theorem 5.1]{KS16} express this class as
\[
             \sum_{r,i}[\kappa_r(h_{ri})]\otimes\nu_{ri},\qquad
   \nu_{ri}:\Sym^r H\longrightarrow\operatorname{Hom}(D_2,D_1).
\]
Here the maps are horizontal, \(h_{ri}\) has weight \(r+2\), and at each \(r\) its listed classes are linearly independent.
Indeed in each isotypic summand take a basis for the span of its cohomology coordinates.
These choices are algebraic over a number field by the de Rham description on the fine curve.
A change of splitting by a zero-cochain removes the exact difference, so the off-diagonal form is the displayed representative, up to its choice of sign.

Write \(s=e^{2\pi iz/a}\) for the marked parameter on this level, with \(q=s^a\), and introduce \(L=\log s\).
The Legendre column connection is the dual of the elliptic de Rham connection in the period frame.
The algebraic polarization identifies this dual with the de Rham bundle, so we may use the Tate frame in each symmetric power.
Here \(\nabla e=n\,dq/q\), \(\nabla n=0\), hence \(e_0=e-aLn,n\) are horizontal.
Normalize the polarization by \(\langle e,n\rangle=1\).
With \(e_B=B e\) and \(e'_B=B'e+2n/(DB)\), the change between the algebraic and the Tate frames has Laurent coefficients integral outside finitely many primes, in both directions, and \(\langle e_B,e'_B\rangle=2/D\).
The same is true of the rational changes of splitting and of the marked quotient coordinates because the modular function field has generators with bounded Fourier denominators, and the leading coefficient of any fixed denominator is a unit outside finitely many primes.
Thus in the horizontal frame the upper and lower blocks of the marked column are \(P(s,L),y\) with entries in \(\mathcal O_{K,S_0}[[s]][s^{-1}][L]\) for a finite set of places \(S_0\).
On the \(m\)-th Fourier mode the operator \(s\partial_s+\partial_L\) is \(m+\partial_L\), which is invertible on \(K[L]\) for \(m\ne0\) and has kernel \(K\) for \(m=0\).
Thus the bottom horizontal block is a constant \(y\in D_{2,\mathrm{sol}}(K)\).
The extension equation becomes
\begin{equation}\label{eq:log-extension}
 (s\partial_s+\partial_L)P
       =a\sum_{r,i}h_{ri}(s)\,\nu_{ri}\big((e_0+aLn)^r\big)y .
\end{equation}
Indeed \(\kappa_r(h)=h e^r\,dq/q\) in the Tate frame.
The horizontal matrices \(\nu_{ri}\) are constant over \(K\) by the same constant-field calculation.

The images of the \(\nu_{ri}\) span a nonzero \(S\)-stable subspace of \(\operatorname{Hom}(D_2,D_1)\).
Its common kernel cannot contain the cyclic vector \(y\).
As \(L\) varies, \((e_0+aLn)^r\) spans \(\Sym^r H_{\mathrm{sol}}\).
At least one polynomial vector \(\nu_{ri}((e_0+aLn)^r)y\) is therefore nonzero.
Take the largest degree \(j\) among these vectors and choose a coordinate \(i_0\) that is nonzero in degree \(j\) for at least one of them.
In coordinate \(i_0\) the coefficient of \(L^j\) on the right of \eqref{eq:log-extension} is a sum \(\sum_r H_r\), where \(H_r\) is a linear combination of the \(h_{ri}\). At least one \([\omega_{H_r}]\) is nonzero by independence within each weight.

On every nonzero Fourier mode, \((m+\partial_L)^{-1}\) preserves degree and divides the highest coefficient by \(m\).
Consequently
\[
          [s^m L^j]P_{i_0}=\frac1m\sum_r[s^m]H_r\qquad(m\ne0).
\]
By \eqref{eq:primitive}, multiplying the right-hand side by the cusp period \(a\) gives the coefficients of the first Fourier primitive of \(\sum_r H_r\), which is therefore integral outside \(S_0\) by the integrality of \(P_{i_0}\).
Lemma~\ref{lem:mixed} now gives \([\omega_{H_r}]=0\) in every weight, a contradiction.
\end{proof}

\subsection{Polynomial expressions in the Legendre periods}
By Proposition~\ref{prop:split-kernel}, the solution representation of \(V\) is a representation of \(S=\mathrm{SL}_2\).
Complete reducibility and the Picard--Vessiot equivalence \cite[Theorem 1.5.2]{Sin08} give a differential isomorphism over \(\C(C)\)
\[
                 V\simeq\bigoplus_{d\ge0}(\Sym^d H)^{m_d}.
\]
The marked solution column is fixed by \(T^M\), since its entries are derivatives of the periodic branch \(g\) in a modular parameter.
In the period frame \((B,B')^t,(zB,(zB)')^t\), this translation adds twice the first column to the second.
Its fixed line in \(\Sym^d H_{\mathrm{sol}}\) is therefore generated by \((B,B')^{\otimes d}\).
Taking the marked scalar coordinate in the displayed differential isomorphism gives
\[
                    g\in \C(C)[B,B']=\C(C)[b,b_x].
\]
\begin{corollary}\label{cor:monodromy-degrees}
For any nonzero \(g=P(b,b_x)\) with \(P=\sum_dP_d\in \C(C)[X,Y]\) written in homogeneous parts, put \(W_M=\langle g\circ\gamma:\gamma\in\Gamma(M)\rangle_{\C}\).
Under the standard period action its decomposition is
\[
                  W_M\simeq\bigoplus_{d:\,P_d\ne0}\Sym^d\C^2 .
\]
In particular the degrees occurring in \(P\) are exactly the Jordan block sizes of \(T^M\) on \(W_M\) minus one, each with multiplicity one.
On the full \(\Gamma(2)\)-orbit span the same sizes occur, possibly with higher multiplicities.
\end{corollary}
\begin{proof}
The period action of \(\Gamma(M)\) is Zariski dense in \(S\), and \(\C(C)\) is fixed.
For \(P_d\ne0\), the equivariant map given on pure powers by
\[
 (a,c)^{\otimes d}\longmapsto P_d\big(ab+c\tau b,\,ab_x+c(\tau b)_x\big)
\]
has irreducible source and nonzero image in the period field, so its image is the copy of \(\Sym^d\C^2\) spanned by the translates of \(P_d\).
The diagonal torus sends \(P\) to \(\sum_d t^dP_d\), so every \(P_d\) belongs to the orbit span.
The summands of distinct degrees are nonisomorphic, proving the decomposition.
A nonidentity unipotent acts on \(\Sym^d\C^2\) by one Jordan block of size \(d+1\).
Finally the full orbit span is a sum of translates of \(W_M\) by coset representatives of \(\Gamma(M)\) in \(\Gamma(2)\).
On restriction to \(\Gamma(M)\), each conjugate representation is isomorphic to the original one, since conjugation is induced by the same conjugation of the standard period matrices.
Thus their sum is semisimple with the indicated constituents and contains \(W_M\).
\end{proof}

To finish the proof of Proposition~\ref{prop:marked}, every element of \(W_M\) has a Laurent expansion polynomial of degree at most \(r\) in \(\log t\).
Translation by \(M\) fixes \(t\) and adds \(2\pi i\) to \(\log t\), so \((T^M-1)^{r+1}W_M=0\).
Corollary~\ref{cor:monodromy-degrees} gives \(\deg P\le r\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:integral}]
Return to \(g=b^{-k_0}F_j=\sum_i\alpha_i g_i\) from Section~\ref{sec:integral}.
Since \(q_2=t^{M/2}\), Proposition~\ref{prop:marked} applied to the \(g_i\) yields
\[
                g=\sum_{i+j\le \dim W-1} h_{ij}b^i b_x^j,\qquad h_{ij}\in \C(C) .
\]
The polynomial is unique by algebraic independence of \(b,b_x\).
The field \(\C(C)\) is generated over \(\C\) by modular functions with rational expansions \cite[Lemmas 4.2.2--4.2.3]{CDT25}.
By uniqueness every automorphism of \(\C/K\) fixes the Fourier coefficients of the \(h_{ij}\), so they lie in \(K\).

If some \(h_{ij}\) had a pole at an interior point, their leading coefficients at the maximal pole order would give a nonzero polynomial vanishing on the \(\Gamma(M)\)-orbit of \((b,b_x)\) at that point.
This orbit is Zariski dense in \(\mathbb A^2\), since it is the image of the first-column orbit of \(\Gamma(M)\) under the invertible period matrix with determinant \(\tau_x b^2\).
Thus \(h_{ij}\in M_0^!(\Gamma(M))\).
With \(\theta=(2\pi i)^{-1}d/d\tau\), the Serre derivative gives
\begin{equation}\label{eq:serre-bx}
 b_x=\frac{\theta b-E_2b/12}{\theta x}
                   +\frac{b}{12\theta x}\,E_2 ,\qquad
 \theta x=\tfrac12 x(1-16x)b^2 .
\end{equation}
The Serre derivative \(\theta b-E_2b/12\) has weight three, and \(\theta x\) has weight two and no zeros on \(\HH\), since \(x\) avoids \(0,1/16,\infty\) there and \(b\ne0\).
Thus the two coefficients are weakly holomorphic modular forms of weights one and minus one respectively, and the second is nonzero.
For each nonzero homogeneous part \(P_d\), the form \(b^{k_0}P_d(b,b_x)\) has weight \(k_0+d\) and depth equal to the degree of \(P_d\) in its second argument.
By Corollary~\ref{cor:monodromy-degrees}, the values of \(d+1\) are exactly the Jordan block sizes of \(T^M\) on \(W\).
\end{proof}

Every allowed collection of weights and depths already occurs in vector weight zero.
For a finite nonempty set \(\mathcal D\subset\Z_{\ge0}\) and integers \(0\le j_d\le d\), take
\[
                 g=\sum_{d\in\mathcal D} b^{d-j_d} b_x^{j_d}.
\]
Both \(b\) and \(b_x\) have integral Fourier expansions by \eqref{eq:criterion-leg}.
The two pairs \((b,\tau b)\) and \((b_x,(\tau b)_x)\) transform linearly under \(\Gamma(2)\), with \(-I\) acting trivially.
Inducing the span of their indicated products to the full group realizes \(g\) as a component of a logarithmic vector-valued modular form.
Its weights are the elements of \(\mathcal D\), and its depth in weight \(d\) is exactly \(j_d\) by \eqref{eq:serre-bx}.
In particular \(g=b_x^r\) has depth \(r=\dim W-1\), since its \(\Gamma(2)\)-translates lie in the \(r\)-th symmetric power of the second pair and its \(\Gamma(M)\)-translates already span that power.

\subsection*{AI Use Disclosure}
The present project grew out of our work on ordinary primes for \(\Delta\) \cite{WangDelta}. We developed the initial framework for the general case. The proof presented here took shape through successive conversations with OpenAI Codex, which helped us explore and test constructions and develop and refine arguments. We also used Codex to locate references and prepare the manuscript.

At present, we have no plans to submit this version of the manuscript for publication.


\begin{thebibliography}{99}
\raggedright
\bibitem{And00}
Y. Andr\'e, S\'eries Gevrey de type arithm\'etique, I. Th\'eor\`emes de puret\'e et de dualit\'e,
\textit{Ann. of Math.} (2) \textbf{151} (2000), 705--740.
\href{https://doi.org/10.2307/121045}{doi:10.2307/121045}.
\bibitem{And04}
Y. Andr\'e, Sur la conjecture des \(p\)-courbures de Grothendieck--Katz et un probl\`eme de Dwork,
in \textit{Geometric Aspects of Dwork Theory}, Vol.~I, de Gruyter, Berlin, 2004, 55--112.
\href{https://doi.org/10.1515/9783110198133.1.55}{doi:10.1515/9783110198133.1.55}.
\bibitem{BDM24}
K. B\"onisch, C. Duhr and S. Maggio, Some conjectures around magnetic modular forms,
\href{https://arxiv.org/abs/2404.04085v1}{arXiv:2404.04085v1} (2024).
\bibitem{BCL09}
J.-B. Bost and A. Chambert-Loir, Analytic curves in algebraic varieties over number fields,
in \textit{Algebra, Arithmetic, and Geometry: In Honor of Yu. I. Manin}, Vol. I, Progr. Math. \textbf{269}, Birkh\"auser, Boston, 2009, 69--124.
\href{https://doi.org/10.1007/978-0-8176-4745-2_3}{doi:10.1007/978-0-8176-4745-2\_3}.
\bibitem{BCG+25}
G. Boxer, F. Calegari, T. Gee, J. Newton and J. A. Thorne,
The Ramanujan and Sato--Tate conjectures for Bianchi modular forms,
\textit{Forum Math. Pi} \textbf{13} (2025), e10.
\href{https://doi.org/10.1017/fmp.2024.29}{doi:10.1017/fmp.2024.29}.
\bibitem{Buz03}
K. Buzzard, Analytic continuation of overconvergent eigenforms,
\textit{J. Amer. Math. Soc.} \textbf{16} (2003), 29--55.
\href{https://doi.org/10.1090/S0894-0347-02-00405-8}{doi:10.1090/S0894-0347-02-00405-8}.
\bibitem{CDT25}
F. Calegari, V. Dimitrov and Y. Tang, The unbounded denominators conjecture,
\textit{J. Amer. Math. Soc.} \textbf{38} (2025), 627--702.
\href{https://doi.org/10.1090/jams/1053}{doi:10.1090/jams/1053}.
\bibitem{CDT24}
F. Calegari, V. Dimitrov and Y. Tang, The linear independence of \(1,\zeta(2)\), and \(L(2,\chi_{-3})\),
\href{https://arxiv.org/abs/2408.15403v2}{arXiv:2408.15403v2}, \S15.5.
\bibitem{Cha89}
M. Chardin, Une majoration de la fonction de Hilbert et ses cons\'equences pour l'interpolation alg\'ebrique,
\textit{Bull. Soc. Math. France} \textbf{117} (1989), 305--318.
\href{https://www.numdam.org/item/BSMF_1989__117_3_305_0/}{NUMDAM}.
\bibitem{Col96}
R. F. Coleman, Classical and overconvergent modular forms,
\textit{Invent. Math.} \textbf{124} (1996), 215--241.
\href{https://doi.org/10.1007/s002220050051}{doi:10.1007/s002220050051}.
\bibitem{DR14}
H. Darmon and V. Rotger, Diagonal cycles and Euler systems I: A \(p\)-adic Gross--Zagier formula,
\textit{Ann. Sci. \'Ec. Norm. Sup\'er.} (4) \textbf{47} (2014), 779--832.
\href{https://doi.org/10.24033/asens.2227}{doi:10.24033/asens.2227}.
\bibitem{Del70}
P. Deligne, \textit{\'Equations diff\'erentielles \`a points singuliers r\'eguliers},
Lecture Notes in Math. \textbf{163}, Springer-Verlag, Berlin--New York, 1970.
\bibitem{Del74}
P. Deligne, La conjecture de Weil. I,
\textit{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{43} (1974), 273--307.
\href{https://doi.org/10.1007/BF02684373}{doi:10.1007/BF02684373}.
\bibitem{DM82}
P. Deligne and J. S. Milne, Tannakian categories,
in \textit{Hodge Cycles, Motives, and Shimura Varieties}, Lecture Notes in Math. \textbf{900},
Springer-Verlag, Berlin, 1982, 101--228.
\href{https://www.jmilne.org/math/xnotes/tc.html}{Corrected text}.
\bibitem{DI95}
F. Diamond and J. Im, Modular forms and modular curves,
in \textit{Seminar on Fermat's Last Theorem}, CMS Conf. Proc. \textbf{17},
Amer. Math. Soc., Providence, RI, 1995, 39--133.
\bibitem{Fis18}
S. Fischler, Shidlovsky's multiplicity estimate and irrationality of zeta values,
\textit{J. Aust. Math. Soc.} \textbf{105} (2018), 145--172.
\href{https://doi.org/10.1017/S1446788717000386}{doi:10.1017/S1446788717000386}.
\bibitem{FM14}
C. Franc and G. Mason, Fourier coefficients of vector-valued modular forms of dimension 2,
\textit{Canad. Math. Bull.} \textbf{57} (2014), 485--494.
\href{https://doi.org/10.4153/CMB-2014-007-3}{doi:10.4153/CMB-2014-007-3}.
\bibitem{Gee09}
T. Gee, The Sato--Tate conjecture for modular forms of weight 3,
\textit{Doc. Math.} \textbf{14} (2009), 771--800.
\href{https://doi.org/10.4171/DM/289}{doi:10.4171/DM/289}.
\bibitem{Gou97}
F. Q. Gouv\^ea, Non-ordinary primes: a story,
\textit{Experiment. Math.} \textbf{6} (1997), 195--205.
\href{https://emis.de/ft/51939}{Electronic edition}.
\bibitem{Hid86}
H. Hida, Iwasawa modules attached to congruences of cusp forms,
\textit{Ann. Sci. \'Ecole Norm. Sup.} (4) \textbf{19} (1986), 231--273.
\href{https://doi.org/10.24033/asens.1507}{doi:10.24033/asens.1507}.
\bibitem{Kat75}
N. M. Katz, Higher congruences between modular forms,
\textit{Ann. of Math.} (2) \textbf{101} (1975), 332--367.
\href{https://doi.org/10.2307/1970994}{doi:10.2307/1970994}.
\bibitem{KM85}
N. M. Katz and B. Mazur, \textit{Arithmetic Moduli of Elliptic Curves},
Ann. of Math. Stud. \textbf{108}, Princeton Univ. Press, Princeton, NJ, 1985.
\bibitem{KS16}
M. Kazalicki and A. J. Scholl, Modular forms, de Rham cohomology and congruences,
\textit{Trans. Amer. Math. Soc.} \textbf{368} (2016), 7097--7117.
\href{https://doi.org/10.1090/tran/6595}{doi:10.1090/tran/6595}.
\bibitem{Ked15}
K. S. Kedlaya, Local and global structure of connections on nonarchimedean curves,
\textit{Compos. Math.} \textbf{151} (2015), 1096--1156.
\href{https://arxiv.org/abs/1301.6309v3}{Preprint v3}. See the corrigendum \cite{KS17}.
\bibitem{KS17}
K. S. Kedlaya and A. Shiho, Corrigendum: Local and global structure of connections on nonarchimedean curves,
\textit{Compos. Math.} \textbf{153} (2017), 2658--2665.
\href{https://doi.org/10.1112/S0010437X17007461}{doi:10.1112/S0010437X17007461}.
\bibitem{KM11}
M. Knopp and G. Mason, Logarithmic vector-valued modular forms,
\textit{Acta Arith.} \textbf{147} (2011), 261--282.
\href{https://doi.org/10.4064/aa147-3-6}{doi:10.4064/aa147-3-6}.
\bibitem{KM12}
M. Knopp and G. Mason, Logarithmic vector-valued modular forms and polynomial-growth estimates of their Fourier coefficients,
\textit{Ramanujan J.} \textbf{29} (2012), 213--223.
\href{https://doi.org/10.1007/s11139-011-9363-5}{doi:10.1007/s11139-011-9363-5}.
\bibitem{LR10}
N. Lygeros and O. Rozier, A new solution to the equation \(\tau(p)\equiv0\pmod p\),
\textit{J. Integer Seq.} \textbf{13} (2010), Article 10.7.4.
\href{https://cs.uwaterloo.ca/journals/JIS/VOL13/Lygeros/lygeros5.html}{Electronic edition}.
\bibitem{Mil17}
J. S. Milne, \textit{Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field},
Cambridge Stud. Adv. Math. \textbf{170}, Cambridge Univ. Press, Cambridge, 2017.
\href{https://doi.org/10.1017/9781316711736}{doi:10.1017/9781316711736}.
\bibitem{DLMF}
F. W. J. Olver et al., eds., \textit{NIST Digital Library of Mathematical Functions},
\url{https://dlmf.nist.gov/}.
\bibitem{PZ22}
V. Pa\c sol and W. Zudilin, Magnetic (quasi-)modular forms,
\textit{Nagoya Math. J.} \textbf{248} (2022), 849--864.
\href{https://doi.org/10.1017/nmj.2022.11}{doi:10.1017/nmj.2022.11}.
\bibitem{Rib77}
K. A. Ribet, Galois representations attached to eigenforms with Nebentypus,
in \textit{Modular Functions of One Variable V}, Lecture Notes in Math. \textbf{601},
Springer-Verlag, Berlin, 1977, 18--52.
\href{https://doi.org/10.1007/BFb0063943}{doi:10.1007/BFb0063943}.
\bibitem{RS62}
J. B. Rosser and L. Schoenfeld, Approximate formulas for some functions of prime numbers,
\textit{Illinois J. Math.} \textbf{6} (1962), 64--94.
\href{https://doi.org/10.1215/ijm/1255631807}{doi:10.1215/ijm/1255631807}.
\bibitem{Ser81}
J.-P. Serre, Quelques applications du th\'eor\`eme de densit\'e de Chebotarev,
\textit{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{54} (1981), 123--201.
\href{https://doi.org/10.1007/BF02698692}{doi:10.1007/BF02698692}.
\bibitem{Sin08}
M. F. Singer, Galois theory of linear differential equations,
in \textit{Algebraic Theory of Differential Equations}, London Math. Soc. Lecture Note Ser. \textbf{357},
Cambridge Univ. Press, Cambridge, 2008, 1--82.
\href{https://arxiv.org/abs/0712.4124}{Author's numbered text}.
\bibitem{Stacks}
The Stacks Project Authors, \textit{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/0553}{Tag 0553},
\href{https://stacks.math.columbia.edu/tag/0574}{Tag 0574} and
\href{https://stacks.math.columbia.edu/tag/05F6}{Tag 05F6}.
\bibitem{Suh20}
J. Suh, Ordinary primes in Hilbert modular varieties,
\textit{Compos. Math.} \textbf{156} (2020), 647--678.
\href{https://doi.org/10.1112/S0010437X19007826}{doi:10.1112/S0010437X19007826}.
\bibitem{WangDelta}
H. Wang, S. Yi and B. Zhang,
A positive proportion of primes are ordinary for Ramanujan's discriminant,
\href{https://arxiv.org/abs/2612.16169}{arXiv:2612.16169}, 2026.
\bibitem{WZ26}
T. Wang and P. Zhang, Ordinary primes for \(\mathrm{GL}_2\)-type abelian varieties and weight \(2\) modular forms,
\textit{Mathematika} \textbf{72} (2026), e70081.
\href{https://doi.org/10.1112/mtk.70081}{doi:10.1112/mtk.70081}.
\bibitem{Zem15}
S. Zemel, On quasi-modular forms, almost holomorphic modular forms, and the vector-valued modular forms of Shimura,
\textit{Ramanujan J.} \textbf{37} (2015), 165--180.
\href{https://doi.org/10.1007/s11139-014-9602-7}{doi:10.1007/s11139-014-9602-7}.
\end{thebibliography}
\end{document}